\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,xcolor}

\usepackage[expansion=false]{microtype}
\usepackage[a4paper,textwidth=160mm,textheight=237mm,
            headheight=14pt,headsep=7mm,footskip=11mm,centering]{geometry}
\definecolor{ink}{HTML}{1B3954}
\usepackage[unicode,bookmarksnumbered=true,colorlinks=true,
 linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\E}{\mathcal E}
\newcommand{\T}{\mathcal T}
\newcommand{\M}{\mathcal M}
\newcommand{\PP}{\mathcal P}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\GG}{\mathbb G}
\newcommand{\id}{\mathrm{id}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Perf}{\operatorname{Perf}}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\fib}{\operatorname{fib}}
\newcommand{\cofib}{\operatorname{cofib}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\mbox{\textup{arXiv:}\nolinkurl{#1}}}}
\newcommand{\bibpaper}[2]{\href{https://arxiv.org/abs/#1}{\emph{#2}}, \arxiv{#1}.}
\newcommand{\im}{\operatorname{im}}
\newcommand{\colim}{\operatorname*{colim}}
\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\thick}{\operatorname{thick}}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cH}{\mathcal H}
\newcommand{\Del}{\Delta}
\newcommand{\one}{\mathbf 1}
\newcommand{\QCoh}{\operatorname{QCoh}}
\newcommand{\intropart}[2]{\par\addvspace{.9\baselineskip}\noindent\pdfbookmark[2]{#2}{#1}\textbf{#2}\par\nobreak\smallskip\noindent\ignorespaces}

\title{Nongeometric smooth proper categories}
\hypersetup{pdftitle={Nongeometric smooth proper categories},pdfauthor={}}
\date{}
\begin{document}
\begin{abstract}
Over every field $k$ we construct a smooth proper $k$-linear stable
$\infty$-category $\mathcal C$ with $K_{-1}(\mathcal C)\cong\mathbb Z/2$.
It cannot occur as an admissible subcategory of $\operatorname{Perf}(X)$
for any smooth projective $X/k$. Two changes of scalars over $\operatorname{Perf}(B\mathbb G_m)$
send an exceptional graded module over a finite-dimensional
weight-graded algebra to spherical objects $U_-\in\mathcal D_-$ and
$U_+\in\mathcal D_+$ of dimensions $-1$ and $3$, respectively.
For $\mathcal Q=\operatorname{Perf}(k[\beta^{\pm1}])$, $|\beta|=2$,
we construct localizations $p_i\colon\mathcal P_i=\mathcal D_i/\operatorname{thick}(U_i)\to\mathcal Q$
and form their pullback $\mathcal C=\mathcal P_-\times_{\mathcal Q}\mathcal P_+$.
Both maps on $K_0$ have image $2\mathbb Z$ in $K_0(\mathcal Q)=\mathbb Z$,
and the boundary of the free periodic module generates $K_{-1}(\mathcal C)$.
More generally, we realize every finite abelian group in any prescribed
negative degree with vanishing in all lower degrees. The examples satisfy
the integral K\"unneth formula for algebraic $K$-theory with every small
$k$-linear stable category.
\end{abstract}
\maketitle

\section{Introduction}

Orlov asks whether a smooth proper noncommutative scheme can
fail to be geometric \cite[Definition~4.3 and Question~4.4]{Or}.
Geometricity means admitting a fully faithful functor with both
adjoints into $\Perf(X)$ for some smooth projective scheme $X$.

Over a field $k$ we work with small idempotent-complete $k$-linear
stable $\infty$-categories. Such a category is \emph{proper} if
each $\Hom(X,Y)$ is perfect over $k$, and \emph{smooth} if its
diagonal bimodule is perfect.

\begin{mainthm}\label{th:main}
Let $k$ be a field, $A$ a finite abelian group and $n\ge1$ an
integer. There is a smooth proper $k$-linear stable $\infty$-category
$\C$ such that its nonconnective algebraic $K$-theory satisfies
\[
                  K_{-n}(\C)\cong A,\qquad K_j(\C)=0\quad(j<-n),
\]
and such that for every small $k$-linear stable category $\B$ the
exterior product
\[
                 K(\C)\otimes_{K(k)}K(\B)
                    \longrightarrow K(\C\otimes_k\B)
\]
is an equivalence of spectra.
\end{mainthm}

The case $A=\ZZ/2$, $n=1$ answers Orlov's question over every field.
An admissible embedding splits on $K$-theory and $\Perf(X)$ has
no negative $K$-groups by regularity and \cite[Theorem~1.2]{AGH}.
A nonzero $K_{-1}$ also excludes any bounded $t$-structure
by \cite[Theorem~1.1]{AGH}.

We first construct $\C_m$ with $K_{-1}(\C_m)\cong\ZZ/m$ for
$m\ge2$. For $i\in\{-,+\}$ choose a smooth proper category $\D_i$ and a
$d_i$-spherical object $U_i\in\D_i$ as in Proposition~\ref{prop:input}.
For some even $e>0$ their dimensions and Euler images
\textup{(Definitions~\ref{def:spherical} and~\ref{def:euler})} satisfy
\[
 d_-=1-e,\qquad d_+=1+e,\qquad
 \im\big(\chi(U_i,-)\colon K_0(\D_i)\to\ZZ\big)=m\ZZ .
\]
Put $\PP_i=\D_i/\thick(U_i)$ and $\cQ_e=\Perf(k[\beta^{\pm1}])$, $|\beta|=e$.
The functors $\Hom_{\D_i}(U_i,-)$ induce localizations
$p_i\colon\PP_i\to\cQ_e$ \textup{(Section~\ref{sec:sphere})}.
We take their pullback
\begin{equation}\label{eq:cm}
 \C_m := \PP_-\times_{\cQ_e}\PP_+.
\end{equation}
By Theorem~\ref{th:glue}, $\C_m$ is smooth and proper with
$K_{-1}(\C_m)\cong\ZZ/m$. Tensor powers and finite direct sums
then give Theorem~\ref{th:main}.

\newpage
\intropart{reduction}{Reduction of Theorem~\ref{th:main} to the construction of two spherical objects}

We specify the hypotheses on $U_i\in\D_i$ and define the
two functors $p_i$ in \eqref{eq:cm}.

\begin{definition}[Sphericity]\label{def:spherical}
Let $\D$ be proper and $d\ne0$ an integer. An object $U\in\D$ is
\emph{$d$-spherical} if there is an equivalence of $k$-modules
$\End_\D(U)\simeq k\oplus k[-d]$ identifying the unit with the
first summand, such that projection to the second makes the pairing
\begin{equation}\label{eq:pair}
 \Hom_\D(X,U)\otimes_k\Hom_\D(U,X)
 \xrightarrow{\ \mathrm{composition}\ }\End_\D(U)
 \xrightarrow{\ \Tr\ } k[-d]
\end{equation}
perfect for every $X\in\D$. Thus
$\Hom_\D(X,U)\to\Hom_\D(U,X)^\vee[-d]$ is an equivalence.
\end{definition}

For $d_-=1-e$ and $d_+=1+e$, morphisms in $\PP_-$ become
$e$-periodic in sufficiently negative degrees, those in $\PP_+$
in sufficiently positive degrees \textup{(Proposition~\ref{prop:tails})}.
For $m=2$ we use $e=2$, hence $(d_-,d_+)=(-1,3)$.

\begin{definition}[Euler pairing]\label{def:euler}
For a proper category $\D$ the Euler pairing on $K_0(\D)$ is
\[
             \chi(X,Y)=\sum_j(-1)^j\dim_k H^j\Hom_\D(X,Y).
\]
The \emph{Euler image} of $U$ is the subgroup
$\im(\chi(U,-)\colon K_0(\D)\to\ZZ)$.
\end{definition}

For $m=2$ the integers $\chi(U_i,X)$ must have greatest common
divisor two for each $i$. We use exceptional collections to compute
these divisors and ensure $K_j(\D_i)=0$ for $j<0$
\textup{(Lemma~\ref{lem:additive})}.

\begin{definition}[Exceptional collections]\label{def:collection}
An object $X$ is \emph{exceptional} if the unit $k\to\End(X)$
is an equivalence. An \emph{exceptional collection} is a sequence
of exceptional objects $X_1,\ldots,X_s$ with $\Hom(X_j,X_i)=0$
for $j>i$. It is \emph{full} if the $X_i$ generate the category
under finite stable constructions and retracts.
\end{definition}

We require each $\D_i$ to be a retract of a proper category with
a full exceptional collection. In Proposition~\ref{prop:input}(i)
both $\D_i$ have such collections. In part~\textup{(ii)} the
retraction onto $\D_+$ is the projection to a right orthogonal
\textup{(Lemma~\ref{lem:projection})}.

\emph{The two maps to the periodic category.}
Put $R_i=\End_{\D_i}(U_i)$ and let $\cH_i$ be the category of
right $R_i$-modules perfect over $k$. The functor
$r_i(X)=\Hom_{\D_i}(U_i,X)$ takes $U_i$ to $R_i$, hence
$\thick(U_i)$ to $\Perf(R_i)$. Write $\bar r_i$ for the induced
functor on quotients. The maps in \eqref{eq:cm} are
\begin{equation}\label{eq:periodmap}
 p_i\colon\PP_i\xrightarrow{\ \bar r_i\ }
       \cH_i/\Perf(R_i)\xrightarrow{\ \sim\ }\Perf(k[u_i^{\pm1}])
                     \xrightarrow{\ \sim\ }\cQ_e .
\end{equation}
Lemmas~\ref{lem:resgen} and~\ref{lem:residue} give a right $R_i$-module $\kappa_i$
with underlying $k$-module $k$ and $\End_{R_i}(\kappa_i)\simeq k[u_i]$,
where $|u_i|=1-d_i$. For the image $\bar X$ of $X\in\D_i$ we have
\[
 p_i(\bar X)\simeq
 \Hom_{R_i}\bigl(\kappa_i,\Hom_{\D_i}(U_i,X)\bigr)
       \otimes_{k[u_i]}k[\beta^{\pm1}],
 \qquad u_-\mapsto\beta,\quad u_+\mapsto\beta^{-1}.
\]
We call a Verdier quotient followed by idempotent completion a
\emph{localization}. In the next theorem $\lambda_i$ denotes
the composite of the two equivalences in \eqref{eq:periodmap}.

\newpage
\begin{mainthm}[Pullback of two quotients by spherical objects]\label{th:glue}
Let $k$ be a field and $e>0$ an even integer. For $i\in\{-,+\}$ let
$\D_i$ be a smooth proper $k$-linear stable category and a retract
of a proper category with a full exceptional collection. Suppose
$U_i\in\D_i$ is $d_i$-spherical, where $d_-=1-e$ and $d_+=1+e$.
Assume that the Euler images are nonzero and write
\[
 \im\big(\chi(U_i,-)\colon K_0(\D_i)\to\ZZ\big)=m_i\ZZ,
 \qquad m_i>0 .
\]
Put $R_i=\End_{\D_i}(U_i)$ and let $\cH_i$ consist of the right
$R_i$-modules perfect over $k$. There are equivalences
$\lambda_i\colon\cH_i/\Perf(R_i)\simeq\cQ_e=\Perf(k[\beta^{\pm1}])$,
$|\beta|=e$, with the following properties. The functors
\[
 p_i\colon\PP_i=\D_i/\thick(U_i)\longrightarrow\cQ_e,\qquad
 \bar X\longmapsto\lambda_i\bigl(\overline{\Hom_{\D_i}(U_i,X)}\bigr)
\]
are localizations, where bars denote images in the idempotent-completed
quotients. Signed rank identifies $K_0(\cQ_e)$ with $\ZZ$ and satisfies
\begin{equation}\label{eq:overviewrank}
  \sum_{j=0}^{e-1}(-1)^j\dim_k H^j(p_i\bar X)=\chi(U_i,X)
               \qquad (X\in\D_i).
\end{equation}

The pullback $\C=\PP_-\times_{\cQ_e}\PP_+$ is smooth and proper.
For $m=\gcd(m_-,m_+)$ and every $n\ge1$, its nonconnective
$K$-theory satisfies
\[
     K_{-n}(\C^{\otimes n})\cong\ZZ/m,\qquad K_j(\C^{\otimes n})=0
                    \quad(j<-n).
\]
The boundary $K_0(\cQ_e)\to K_{-1}(\C)$ for the pullback sends
the free periodic module to a generator.
For every small $k$-linear stable category $\B$ the exterior product
\begin{equation}\label{eq:overviewkun}
             K(\C)\otimes_{K(k)} K(\B)
                   \longrightarrow K(\C\otimes_k\B)
\end{equation}
is an equivalence of spectra.
\end{mainthm}

It remains to construct pairs with $m_-=m_+=m$ and $e=2\ell$.
Part~\textup{(i)} alone suffices for Orlov's question.

\begin{proposition}[Pairs of spherical objects]\label{prop:input}
Over any field $k$, for each choice of $m,\ell$ below there are
smooth proper $k$-linear stable categories
$\D_-,\D_+$ and objects $U_-\in\D_-$, $U_+\in\D_+$, spherical
of dimensions $1-2\ell,1+2\ell$ respectively, both with Euler
image $m\ZZ$. The category $\D_-$ has a full exceptional collection
of length eight.
\begin{enumerate}
\item For $m=2$ and $\ell=1$, $\D_+$ has a full
exceptional collection of length eight.
\item For any $m\ge2$ and $\ell=2m-1$, the category $\D_+$ is the
right orthogonal to an exceptional collection of length $\ell-1$
in a smooth proper category with a full exceptional collection of
length $8\ell$. In particular it is a retract of that category.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{th:main}]
In \eqref{eq:cm} use Proposition~\ref{prop:input}(i) with $e=2$
for $m=2$ and Proposition~\ref{prop:input}(ii) with $e=4m-2$ for $m>2$.
Theorem~\ref{th:glue} applies with $m_-=m_+=m$.

Write $A=\bigoplus_{a=1}^s\ZZ/m_a$ with $m_a\ge2$ and take
\[
                   \C=\bigoplus_{a=1}^s\C_{m_a}^{\otimes n}.
\]
The empty sum gives the zero category. The formulas for diagonals
and morphisms show that finite sums and tensor products preserve
smoothness and properness. On each summand Theorem~\ref{th:glue}
computes the groups, and iterating \eqref{eq:overviewkun} gives
the product formula. Apply additivity.
\end{proof}

We now outline the proof of Theorem~\ref{th:glue}
\textup{(Sections~\ref{sec:sphere}--\ref{sec:kt})} and then
the construction of Proposition~\ref{prop:input}
\textup{(Sections~\ref{sec:scalars}--\ref{sec:example})}.

For Orlov's question alone it suffices to read
Sections~\ref{sec:sphere}--\ref{sec:scalars}
and~\ref{sec:background}--\ref{sec:end},
Proposition~\ref{prop:ordinary} and Section~\ref{sec:short}.

\newpage
\intropart{proofgluing}{Strategy of the proof of Theorem~\ref{th:glue}}

Fix the spherical objects $U_i\in\D_i$ of Theorem~\ref{th:glue}.
We first explain how the maps $p_i\colon\PP_i\to\cQ_e$ determine a
class in $K_{-1}(\C)$ for $\C=\PP_-\times_{\cQ_e}\PP_+$. We then
explain why the dimensions $1-e$ and $1+e$ give smoothness and
properness.

\emph{The boundary of the free periodic module.}
For two localizations $p_i$, Lemma~\ref{lem:mv} gives an exact sequence
\begin{equation}\label{eq:boundary}
 K_0(\PP_-)\oplus K_0(\PP_+)\xrightarrow{\, (p_-)_*-(p_+)_*\,}
 K_0(\cQ_e)\xrightarrow{\ \partial\ } K_{-1}(\C).
\end{equation}
Write $1=[k[\beta^{\pm1}]]$ for the generator of $K_0(\cQ_e)=\ZZ$.
If $\im(p_i)_*=m_i\ZZ$, then
\[
 \ker\partial=m_-\ZZ+m_+\ZZ,\qquad
 \langle\partial(1)\rangle\cong \ZZ/\gcd(m_-,m_+).
\]
In particular, if both images are $2\ZZ$, the class $\partial(1)$
has order two.

\emph{Computing the rank of $p_i\bar X$.}
In \eqref{eq:periodmap} the functor
$\cH_i\to\cH_i/\Perf(R_i)\simeq\cQ_e$ sends
$M_X=\Hom_{\D_i}(U_i,X)$ to $p_i\bar X$ and $\kappa_i$ to
the free periodic module. By Lemma~\ref{lem:resgen}, $M_X$ has
a finite filtration with factors $\kappa_i[-a]$. Since $\kappa_i$
has underlying $k$-module $k$, each factor contributes $(-1)^a$
to the signed rank and to the Euler characteristic. Hence
\[
       [p_i\bar X]=\sum_j(-1)^j\dim_k H^j M_X=\chi(U_i,X).
\]

\emph{Why the two spherical dimensions are complementary.}
Write $x_i$ for the projections of $x\in\C$ and $qx$ for their
common image in $\cQ_e$. For $x,y\in\C$ we have a fiber sequence
\[
 \Hom_\C(x,y)\longrightarrow
 \Hom_{\PP_-}(x_-,y_-)\oplus\Hom_{\PP_+}(x_+,y_+)
 \xrightarrow{\ p_--p_+\ }\Hom_{\cQ_e}(qx,qy).
\]
In degrees $j\ll0$ the first summand maps isomorphically on $H^j$
and the second has zero $H^j$. For $j\gg0$ the roles reverse
\textup{(Proposition~\ref{prop:tails})}. The fiber is therefore
bounded and degreewise finite, proving properness.

For smoothness, Section~\ref{sec:glue} reduces compactness of the
diagonal to compactness of the two bimodules
$(a,b)\mapsto\Hom_{\cQ_e}(p_i a,p_j b)$ for $i\ne j$.
Choose $x_i\in\PP_i$ with $p_i x_i\ne0$ and a large positive
integer $r$ invertible in $k$. The bounds give endomorphisms
$z_-$ and $z_+$ of $x_-$ and $x_+$ of degrees $-er$ and $er$ with
$p_-(z_-)=\beta^{-r}$ and $p_+(z_+)=\beta^r$. By
Lemmas~\ref{lem:localcone} and~\ref{lem:splitcone} a shift of the
mixed bimodule is a direct summand of the compact object
\[
 \cofib\big(1-z_i\otimes z_j^\op\colon
 x_i\otimes x_j^\op\longrightarrow x_i\otimes x_j^\op\big).
\]

\emph{Computing all of $K_{-1}$.}
Idempotent completion can add new objects to $\PP_i$. Thus the
calculation for $\bar X$ alone does not give $\im(p_i)_*$.
Section~\ref{sec:kt} uses the three fiber sequences of
Lemma~\ref{lem:three} to prove
\[
 \im(p_i)_*=m_i\ZZ,\qquad K_{-1}(\C)=\langle\partial(1)\rangle,
       \qquad K_j(\C)=0\quad(j<-1).
\]

\emph{The product formula and the passage to degree $-n$.}
To prove \eqref{eq:overviewkun} it suffices to test $\B=\C^\op$.
Indeed a lift of the diagonal class gives an inverse for every
$\B$ \textup{(Lemma~\ref{lem:duality})}. The three fiber sequences
reduce this test to d\'evissage over $k$. Finally,
$\Sigma K(\C)$ is connective with $\pi_0=\ZZ/m$, so
\[
 K_{-n}(\C^{\otimes n})\cong
 \pi_0\big((\Sigma K(\C))^{\otimes_{K(k)} n}\big)
 \cong (\ZZ/m)^{\otimes_\ZZ n}\cong\ZZ/m .
\]

\newpage
\intropart{proofobjects}{Strategy of the proof of Proposition~\ref{prop:input}}
We now explain the construction in Proposition~\ref{prop:input}(i).
We need spherical dimensions $-1$ and $3$ and Euler image $2\ZZ$
on both sides. We start with one object $U$ in a graded category
$\E$. Only weight zero of its graded endomorphisms contributes to
$\End_\E(U)=H(U,U)_0$. We arrange for a second line in a nonzero
weight and use two changes of scalars to put it in the required degrees.

\begin{mainthm}[Spherical objects by change of scalars]\label{th:change}
Let $k$ be a field and let $\xi\in\Perf(B\GG_m)$ be the
one-dimensional representation of weight one in cohomological
degree zero. Write $\xi^j$ for its tensor powers, with $\xi^0=k$.
Let $\E$ be a small idempotent-complete stable $\infty$-category
with a left action of $\Perf(B\GG_m)$. For all $X,Y\in\E$ assume
that the graded morphism object $H(X,Y)$ belongs to $\Perf(B\GG_m)$,
where its weight-$j$ part is $\Hom_\E(\xi^j\otimes X,Y)$.

Let $U\in\E$ and $c,q\in\ZZ$. Suppose there is an equivalence
\[
                   H(U,U)\simeq k\oplus\xi^c[-q]
\]
with unit the first inclusion. Assume that composition followed
by projection to the second summand gives a perfect pairing
\begin{equation}\label{eq:relative}
             H(X,U)\otimes H(U,X)\longrightarrow\xi^c[-q]
             \qquad (X\in\E).
\end{equation}
If $c\ne0$, then $U$ is exceptional in $\E$.

For $r\in\ZZ$ let $s_r\colon\Perf(B\GG_m)\to\Perf(k)$ be the
$k$-linear monoidal functor given by $s_r(V\otimes\xi^j)=V[rj]$
for $V\in\Perf(k)$. Write $\Perf(k)_r$ for $\Perf(k)$ with
right action $W\cdot a=W\otimes_k s_r(a)$. The change of scalars
\[
 \E\longrightarrow\E_r=\Perf(k)_r\otimes_{\Perf(B\GG_m)}\E,
 \qquad X\longmapsto X_r=k\otimes_{\Perf(B\GG_m)} X
\]
sends $U$ to a $(q-rc)$-spherical object $U_r$ whenever $q-rc\ne0$.
\end{mainthm}

For part~\textup{(i)} we have $s_r(\xi^4[-3])=k[4r-3]$.
Taking $r=1,0$ gives the required pair
\[
 U_-=U_1\in\E_1\ \text{is $(-1)$-spherical},\qquad
 U_+=U_0\in\E_0\ \text{is $3$-spherical}.
\]
The functor $s_r$ is symmetric monoidal exactly when $r$ is even
or $\operatorname{char}k=2$. Section~\ref{sec:scalars} proves
Theorem~\ref{th:change} by transporting the adjunction
$(-\otimes U)\dashv H(U,-)$. Its counit gives composition,
so the right action suffices even for $r=1$.

\emph{Constructing the graded category and its object.}
We still need $\E$ and $U$ with this trace pairing.
Theorem~\ref{th:quiver}, proved in Sections~\ref{sec:background}--\ref{sec:end},
constructs them from a quiver representation. Scalar endomorphisms
give the unit and its dual trace line. Rigidity, meaning that all
first-order deformations come from changes of basis, removes the
intervening self-extensions. Passing to the associated graded
of a filtration reduces the pairing to one quadratic relation
at each vertex.

Proposition~\ref{prop:ordinary} computes the Euler images from
the signed dimensions of the vertex spaces. For the six matrices
of size two in Section~\ref{sec:short} these are $(2,0)$ and
$(2,2)$. Both pairs generate $2\ZZ$. This proves
Proposition~\ref{prop:input}(i) and answers Orlov's question.

\emph{Constructing the pair for general $m$.}
For Proposition~\ref{prop:input}(ii) we need Euler image $m\ZZ$.
If both objects come from Proposition~\ref{prop:ordinary},
the class $\partial(1)\in K_{-1}(\C)$ has order at most two by
Proposition~\ref{prop:divisor}. With trace line $\xi^{2m}[-3]$ and
$\ell=2m-1$, we take $U_-=U_2$ of dimension $1-2\ell$.
For $U_+$ we reduce weights modulo $\ell$. The character shifts
$G_0,\ldots,G_{\ell-1}$ of the resulting object form an exceptional
cycle \textup{(Definition~\ref{def:cycle})}. Let $L$ be left adjoint
to the inclusion of $\langle G_1,\ldots,G_{\ell-1}\rangle^\perp$.
Then $U_+=LG_0$ has dimension $1+2\ell$ by Proposition~\ref{prop:project}.

By Proposition~\ref{prop:both} it remains to find a rigid
representation with scalar endomorphisms on two spaces of
dimension $m$ and trace weight $2m$. Sections~\ref{sec:relations}
and~\ref{sec:example} do this by prescribing the derivatives of
the relations. Section~\ref{sec:ordinary} describes both
constructions by ordinary weight-graded algebras.

\newpage

\intropart{conventions}{Conventions and the algebraic formulation of Orlov's question}
We write $\Hom_\B(X,Y)\in\Mod_k$ for the $k$-module spectrum of
morphisms, viewed also as a complex, and $\Map_\B(X,Y)$ for its
underlying space. Thus $H^m\Hom_\B(X,Y)=\pi_0\Map_\B(X,Y[m])$
and $k[a]$ is concentrated in degree $-a$.
We write $(-)^\vee$ for $k$-linear duality. Functors are exact and
$k$-linear unless otherwise indicated. Tensor products and pullbacks
are derived. Tensor products of categories are over $k$ unless indicated otherwise. We write $\Perf(R)$ for the category of perfect
right $R$-modules. The thick closure of a collection is its closure
under finite stable constructions and retracts.
All Verdier quotients are idempotent-completed.

\emph{Smoothness and properness for algebras.}
Orlov's question can equivalently be stated for $E_1$-algebras
over $k$. Such an algebra $R$ is \emph{proper} if it is perfect
over $k$, and \emph{smooth} if it is perfect as a module over
$R\otimes_k R^\op$. These are precisely the corresponding conditions
on $\Perf(R)$. Indeed the free right module generates $\Perf(R)$, and
the identification of bimodules on $\Perf(R)$ with $R$-bimodules
takes the diagonal to $R$.

Conversely, every smooth proper $\C$ has a single generator.
By smoothness its diagonal belongs to the thick closure of finitely
many elementary bimodules
\[
       (X,Y)\longmapsto\Hom_\C(X,X_i)\otimes_k\Hom_\C(Y_i,Y).
\]
Fix $Y$. The second factors are perfect over $k$ by properness.
Yoneda therefore puts $Y$ in the thick closure of the $X_i$.
Thus $G=\bigoplus_i X_i$ generates $\C$, and mapping out of $G$
gives an equivalence $\C\simeq\Perf(\End_\C(G))$.

The ordinary weight-graded algebra of Section~\ref{sec:ordinary}
defines the initial graded category. For the pullback \eqref{eq:cm}
the algebra in this equivalence is $\End_{\C_m}(G)$ for a generator
$G\in\C_m$.
\section{The quotient by one spherical object}\label{sec:sphere}

We begin the proof of Theorem~\ref{th:glue} by constructing one
of the two localizations. Let $\D$ be proper and $U\in\D$ a
$d$-spherical object, with
$d$ odd and $d\ne1$. Put $e=|1-d|$ and $\PP=\D/\thick(U)$.
Our goal is a functor $p\colon\PP\to\cQ=\cQ_e=\Perf(k[\beta^{\pm1}])$,
$|\beta|=e$. First we construct $p$ and compute its periodic rank.
Then we compare morphisms in the two categories and prove that
$p$ is a localization whenever the Euler image of $U$ is nonzero.

\subsection*{Computing morphisms in a Verdier quotient}
We recall the facts about Verdier quotients used throughout
\cite[\S5]{BGT}. A right module on a small stable category $\B$
is an exact linear functor $\B^\op\to\Mod_k$. Right modules form
$\Ind\B$, since the representables are compact and jointly detect
zero by Yoneda.

\begin{definition}[Local object]
Let $\A\subset\B$ be thick. An object $Z\in\Ind\B$ is
\emph{local} for this inclusion if $\Hom_{\Ind\B}(a,Z)$ vanishes
for every $a\in\A$.
\end{definition}

\begin{lemma}\label{lem:ind}
The Ind-extension of $\B\to\B/\A$ is a localization with kernel
$\Ind\A$. Its right adjoint identifies $\Ind(\B/\A)$ with the local
objects.
Conversely a localization of $\Ind\B$ whose kernel is generated by
objects compact in $\Ind\B$ induces a localization on compact objects.
\end{lemma}
\begin{proof}
A colimit-preserving functor on $\Ind\B$ kills $\Ind\A$ exactly when
its restriction to $\B$ kills $\A$. This identifies the presentable
quotient with $\Ind(\B/\A)$. Its right adjoint is the inclusion of
the right orthogonal to the kernel.
Conversely set $\A=\B\cap\ker L$ for the given localization $L$. By hypothesis $\A$ generates the kernel,
so the same description applies. The local objects are closed under
coproducts by compactness of the generators of the kernel. Thus the
right adjoint preserves colimits and the localization preserves compacts.
\end{proof}

We will use the following formula twice to compare quotient functors.

\begin{lemma}\label{lem:quotientfiber}
Let $T,X,Y\in\B$ and put $R=\End_\B(T)$. For the quotient
$q\colon\B\to\B/\thick(T)$ there is a natural fiber sequence
\[
 \Hom_\B(T,Y)\otimes_R\Hom_\B(X,T)
 \xrightarrow{\ \mathrm{composition}\ }\Hom_\B(X,Y)
 \xrightarrow{\ q\ }\Hom_{\B/\thick(T)}(qX,qY).
\]
\end{lemma}
\begin{proof}
The evaluation map $\Hom_\B(T,Y)\otimes_R T\to Y$ has local
cofiber. Indeed applying $\Hom_{\Ind\B}(T,-)$ gives an equivalence,
since compactness of $T$ lets us commute this functor with colimits.
The source lies in $\Ind(\thick(T))$, so the cofiber represents
the image of $Y$ under the quotient followed by the right adjoint of Lemma~\ref{lem:ind}.
Apply $\Hom_{\Ind\B}(X,-)$ and use compactness of $X$ in the same way.
\end{proof}

\subsection*{The restriction square}
Write $R=\End_\D(U)$, an $E_1$-algebra in $\Mod_k$.
The unit identifies $H^0R$ with $k$, the group $H^d R$ is a
line and the other cohomology groups vanish. We will use $R$
itself throughout.

\begin{definition}[Restriction to the spherical object]
Let $\T=\Perf(R)$, and let $\cH$ consist of all right $R$-modules
perfect over $k$. Properness puts $M_X=\Hom_\D(U,X)$ in $\cH$,
with $R$ acting by precomposition. Since $M_U=R$, restriction gives
\begin{equation}\label{eq:square}
\begin{array}{ccc}
 \D &\xrightarrow{\quad r\colon X\mapsto M_X\quad}&\cH\\[-2pt]
 {\scriptstyle q}\big\downarrow&&\big\downarrow{\scriptstyle \pi}\\
 \PP &\xrightarrow{\quad p\quad}&\cH/\T .
\end{array}
\end{equation}
Here $q$ and $\pi$ are the quotient functors, so $p(qX)\simeq\pi M_X$.
Restriction identifies the two vertical kernels. Its inverse
on the kernels sends $M$ to $M\otimes_R U$, as is checked on the
free module.
\end{definition}

\subsection*{The residue object}
The next construction uses only that $R$ has the two indicated
cohomology groups and $|d-1|\ge2$.

\begin{lemma}\label{lem:resgen}
There exists a right $R$-module $\kappa$ with underlying $k$-module
$k$. Every object of $\cH$ is an iterated extension of its shifts.
There is a cofiber sequence
\begin{equation}\label{eq:residue}
            \kappa[-d]\longrightarrow R\longrightarrow\kappa
                       \xrightarrow{\ u\ }\kappa[1-d].
\end{equation}
\end{lemma}
\begin{proof}
Start with $M_0=R$ and set $h_j=1+(j+1)(d-1)$. Inductively form
\[
              R[-h_j]\longrightarrow M_j\longrightarrow M_{j+1}
\]
by killing a generator in degree $h_j$. Each $M_j$ has just two
lines, in degrees zero and $h_j$. Indeed the line in degree $h_j$
is removed and the other line of $R[-h_j]$ contributes in degree
$h_j+d-1=h_{j+1}$. These degrees move strictly away from zero.
Thus $\kappa=\colim_j M_j$ has the required underlying module.

For $0\ne M\in\cH$ let $a$ be the least degree of nonzero
cohomology for $d<1$, or the greatest for $d>1$. A nonzero class
in degree $a$ gives a map $M_0[-a]\to M$. It extends inductively to
$\kappa[-a]\to M$ since each obstruction lies in $H^{a+h_j}M=0$.
The total dimension of cohomology drops by one on taking the
cofiber. This proves generation by induction and also shows that
any module with just one line in degree $a$ is equivalent to
$\kappa[-a]$. Apply the latter assertion to the fiber of
$R\to\kappa$ to obtain \eqref{eq:residue}.
\end{proof}

\begin{lemma}\label{lem:residue}
There are equivalences
\[
 \cH\simeq\Perf(k[u]),\qquad\cH/\T\simeq\Perf(k[u^{\pm1}]),
                  \qquad |u|=1-d .
\]
The first sends $\kappa$ to the free module and the quotient
functor inverts $u$.
\end{lemma}
\begin{proof}
Write $B=\End_R(\kappa)$. Applying $\Hom_R(-,\kappa)$ to the
construction of Lemma~\ref{lem:resgen} expresses $B$ as the limit
of a tower starting at $k$. The fiber at step $j$ is $k[h_j-1]$,
a single line in degree $(j+1)(1-d)$. These degrees differ from
each other and from zero by at least two. Thus at each step one
line is added, and in every fixed degree the tower stabilizes.
Consequently $B$ has one line in each degree $n(1-d)$ for $n\ge0$,
and zero cohomology elsewhere.

Applying the same functor to \eqref{eq:residue} gives
\[
                     B[d-1]\xrightarrow{\,u\,} B\longrightarrow k
\]
with the first map given by precomposition. It follows that the powers
of $u$ span all the lines, starting with the identity. The map from
the free $E_1$-algebra on this one generator to $B$ is therefore an
equivalence. By Lemma~\ref{lem:resgen}, mapping out of $\kappa$
gives the first assertion.

Multiplication followed by the trace makes $R\simeq R^\vee[-d]$
as right $R$-modules. Thus $\Hom_R(\kappa,R)$ is $k[-d]$ over $k$.
Its cohomology generator is killed by $u$ and hence gives an
equivalence from $(k[u]/u)[-d]$. Inverting $u$ kills exactly the
localizing subcategory of all modules generated by this cofiber.
Indeed the local objects are those on which $u$ acts invertibly,
and inversion is the corresponding telescope. Apply Lemma~\ref{lem:ind}.
\end{proof}

We identify $\cH/\T$ with $\cQ$ using $u=\beta$ for $d=1-e$ and
$u=\beta^{-1}$ for $d=1+e$. Thus \eqref{eq:square} gives the
desired functor $p\colon\PP\to\cQ$.

\begin{lemma}\label{lem:rank}
The signed rank $\sum_{j=0}^{e-1}(-1)^j\dim_k H^j(-)$
identifies $K_0(\cQ)$ with $\ZZ$. For
$X\in\D$ and its image $\bar X\in\PP$ one has
\begin{equation}\label{eq:rank}
                     [p\bar X]=\chi(U,X).
\end{equation}
\end{lemma}
\begin{proof}
Every object of $\cQ$ is a finite sum of shifts of the free module.
Indeed its graded cohomology is free on a finite homogeneous basis,
which lifts to maps of modules. The signed rank is additive by the
long exact sequence over one even period and takes value one on the free module.
By Lemmas~\ref{lem:resgen} and \ref{lem:residue}, each factor $\kappa[-j]$
in a filtration of $M_X$ contributes $(-1)^j$ to both sides of
\eqref{eq:rank}.
\end{proof}

\subsection*{The two ends of the morphism complexes}
The next comparison uses the full spherical pairing \eqref{eq:pair}.

\begin{lemma}\label{lem:fib}
For $X,Y\in\D$ the square \eqref{eq:square} gives a fiber sequence
\begin{equation}\label{eq:fiber}
 \Hom_\D(X,Y)\longrightarrow
 \Hom_\PP(\bar X,\bar Y)\oplus\Hom_{\cH}(M_X,M_Y)
 \xrightarrow{\ p-\pi\ } \Hom_{\cQ}(p\bar X,p\bar Y),
\end{equation}
where we use the identification $p\bar X\simeq\pi M_X$ and similarly for $Y$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:quotientfiber} to the vertical arrows, first
with $T=U$ and then with $T=R$. The map of fibers is $M_Y\otimes_R(-)$
applied to the composition map
\[
 \Hom_\D(X,U)\longrightarrow\Hom_R(M_X,R)\simeq M_X^\vee[-d].
\]
Here the last equivalence uses $R\simeq R^\vee[-d]$. The composite
is the equivalence \eqref{eq:pair}, after scaling the trace if needed.
This proves the pullback assertion. The second application only uses
compactness of $M_X$ in $\Ind\cH$.
\end{proof}

\begin{proposition}\label{prop:tails}
For $x,y\in\PP$ the groups $H^j\Hom_\PP(x,y)$ are finite dimensional.
The map
\begin{equation}\label{eq:tail}
 H^j\Hom_\PP(x,y)\longrightarrow H^j\Hom_{\cQ}(px,py)
\end{equation}
has the following behavior depending on the spherical dimension.
\[
\begin{array}{c|c|c|c}
 d& |u|=1-d & j\ll0 & j\gg0\\ \hline
 1-e& e &\text{isomorphism}&\text{source zero}\\
 1+e&-e &\text{source zero}&\text{isomorphism}
\end{array}
\]
\end{proposition}
\begin{proof}
For $x=\bar X$ and $y=\bar Y$, properness of $\D$ makes the
second arrow in \eqref{eq:fiber} an isomorphism on cohomology outside
finitely many degrees. By Lemma~\ref{lem:residue}, the $\cH$ summand
maps by inverting $u$. For $d=1-e$ the map $k[u]\to k[u^{\pm1}]$
is an isomorphism in nonnegative degrees and its source vanishes
in negative degrees. The corresponding statements in sufficiently
positive and sufficiently negative degrees hold for morphisms
between perfect modules by finite constructions and retracts.

Thus for $j\gg0$ the $\cH$ summand already accounts for the entire
target, while for $j\ll0$ only the $\PP$ summand remains. The degree
$|u|=-e$ for $d=1+e$ reverses the conclusions. Degreewise finiteness
follows from the same sequence. The assertions pass to retracts,
which accounts for all $x,y$.
\end{proof}

\subsection*{Lifting a power of the period proves localization}
To finish the construction we lift a large power of the period on
one object at a time.

\begin{lemma}\label{lem:telescope}
If $p$ is nonzero, it is a localization. This holds in particular
if the Euler image of $U$ is nonzero.
\end{lemma}
\begin{proof}
For $y\in\PP$ choose a multiple $i$ of $e$ sufficiently negative for
$d=1-e$, or sufficiently positive for $d=1+e$. By
Proposition~\ref{prop:tails}, multiplication by $\beta^{i/e}$ on $py$
lifts to a map $s\colon y\to y[i]$. Its cofiber is in $\ker p$.
Form the telescope in $\Ind\PP$
\[
 y'=\colim\big(y\longrightarrow y[i]\longrightarrow y[2i]
                     \longrightarrow\cdots\big).
\]
The cofiber of $y\to y'$ is in $\Ind(\ker p)$. For each $x\in\PP$,
\[
 \Hom(x,y')\simeq\colim_n\Hom_\PP(x,y[ni])
 \xrightarrow{\ \sim\ }\colim_n\Hom_{\cQ}(px,py[ni])
 \simeq\Hom_{\cQ}(px,py).
\]
Indeed \eqref{eq:tail} gives an isomorphism eventually in each fixed
degree and the transitions on the right are equivalences.
Thus $y'$ is local for $\ker p$. By Lemma~\ref{lem:ind} this computes
morphisms in the quotient by $\ker p$, proving full faithfulness of
the induced functor. Every nonzero object generates $\cQ$ up to
summands by Lemma~\ref{lem:rank}. The last assertion follows from
\eqref{eq:rank}.
\end{proof}
\section{Smoothness and properness of the pullback}\label{sec:glue}

We now prove smoothness and properness of the pullback in
Theorem~\ref{th:glue}. We first compute its morphisms and diagonal
for two localizations with arbitrary common target $\cQ$.
We then take $\cQ=\cQ_e$ and use the bounds of
Proposition~\ref{prop:tails}.

\subsection*{Pullbacks of localizations}
Let $p_i\colon\PP_i\to\cQ$, $i\in\{-,+\}$, be localizations of
small stable categories. Write $j_i$ for the projections in the
pullback square
\begin{equation}\label{eq:pullsquare}
\begin{array}{ccc}
 \C &\xrightarrow{\quad j_+\quad}&\PP_+\\[-2pt]
 {\scriptstyle j_-}\big\downarrow&&\big\downarrow{\scriptstyle p_+}\\
 \PP_- &\xrightarrow{\quad p_-\quad}&\cQ .
\end{array}
\end{equation}
Write $q=p_-j_-\simeq p_+j_+$ and $x_i=j_i x$. For $x,y\in\C$
we have a fiber sequence
\begin{equation}\label{eq:pullhom}
 \Hom_\C(x,y)\longrightarrow
 \Hom_{\PP_-}(x_-,y_-)\oplus\Hom_{\PP_+}(x_+,y_+)
 \xrightarrow{\ p_--p_+\ }\Hom_\cQ(qx,qy).
\end{equation}

\begin{lemma}\label{lem:doubled}
For $x\in\PP_i$ the object $x\oplus x[1]$ lies in the image of $j_i$.
\end{lemma}
\begin{proof}
Take $j\ne i$. The object $p_i x$ is a summand of some $p_j y$.
The cofiber of the projector onto the complementary summand is
$p_i x\oplus p_i x[1]$. This cofiber belongs to the image of $p_j$,
because the quotient before idempotent completion is full and stable
in $\cQ$. This gives the other component of a lift.
\end{proof}

Write hats for Ind-completions and for extensions preserving colimits.
In particular let $J_i=\widehat j_i$. A subscript $*$ on a functor
between Ind-categories denotes its right adjoint.

\begin{lemma}\label{lem:cover}
The projections $j_i$ are localizations with mutually orthogonal
kernels in both orders. For $i\ne j$ the projection $j_i$ identifies
$\ker j_j$ with $\ker p_i$. On Ind-completions
\begin{equation}\label{eq:cross}
 J_i J_{i,*}\simeq\id,\qquad
 J_i J_{j,*}\simeq\widehat p_{i,*}\widehat p_j\quad(i\ne j).
\end{equation}
\end{lemma}
\begin{proof}
First form $\E=\widehat{\PP}_-\times_{\widehat{\cQ}}\widehat{\PP}_+$.
By \eqref{eq:pullhom} its first projection has fully faithful
right adjoint $a\mapsto(a,\widehat p_{+,*}\widehat p_-a)$,
using the inverse counit. By Lemma~\ref{lem:ind} the kernel of
the projection is $\ker\widehat p_+=\Ind(\ker p_+)$.
The same holds with the signs exchanged.

It remains to see that $\E=\widehat\C$. Objects of $\C$ are compact
in $\E$ by the finite limit formula for morphisms. An object right
orthogonal to them is right orthogonal to the kernel of the first
projection, so lies in the image of its right adjoint. Its first
component receives no maps from any $x\oplus x[1]$ by
Lemma~\ref{lem:doubled}, hence is zero. Thus $\C$ generates $\E$.
Lemma~\ref{lem:ind} now gives the localizations on compacts.
The component descriptions give orthogonality and \eqref{eq:cross}.
\end{proof}

\subsection*{Testing the diagonal}
We next reduce smoothness of $\C$ to four compactness tests. We use
that the tensor product of small stable categories is thickly
generated by elementary tensors, with morphism complexes between
them given by tensor products of morphism complexes.

\begin{lemma}\label{lem:tensorloc}
Tensoring a localization $f$ with a small stable category $\A$ gives
a localization whose kernel is thickly generated by $x\otimes a$
with $x\in\ker f$ and $a\in\A$. Tensoring preserves exact sequences
of small stable categories.
\end{lemma}
\begin{proof}
Exact functors out of the quotient by the indicated objects are
equivalent to bilinear exact functors killing $\ker f$ in their first
variable. The quotient thus has the universal property of the tensor
product with the target of $f$. Tensoring also preserves fully faithful
inclusions, as one checks on elementary tensors.
\end{proof}

\begin{lemma}\label{lem:detect}
Two localizations of a small category with mutually orthogonal
kernels in both orders jointly detect compactness on Ind-completions.
This remains true after taking opposites or tensoring with any small
stable category.
\end{lemma}
\begin{proof}
Let $L_1,L_2$ be the Ind-extensions and let $A$ have compact images.
For a variable target $B$ use the fiber sequence
\[
                  B'\longrightarrow B\longrightarrow L_{1,*} L_1 B .
\]
The fiber $B'$ belongs to $\ker L_1$ and is $L_2$-local, since the
kernels are generated by mutually orthogonal compact objects.
Mapping out of $A$ into the two outside terms is therefore computed
by mapping out of $L_2 A$ and $L_1 A$, respectively. These operations
preserve filtered colimits in $B$, as the right adjoints preserve
colimits by Lemma~\ref{lem:ind}. Thus $A$ is compact.
Orthogonality persists under opposites and, by
Lemma~\ref{lem:tensorloc}, under tensor products.
\end{proof}

\begin{definition}[Extension of a bimodule]
A bimodule is an exact linear functor $\A^\op\otimes\B\to\Mod_k$,
or equivalently an object of $\Ind(\A\otimes\B^\op)$.
Extension along $f\colon\A\to\A'$ and $g\colon\B\to\B'$ is the
Ind-extension of $f\otimes g^\op$, equivalently left Kan extension
along $f^\op\otimes g$. It preserves compact objects, since
restriction preserves colimits.
\end{definition}

\begin{lemma}\label{lem:four}
The extension of the diagonal $\Del_\C(x,y)=\Hom_\C(x,y)$ along
$(j_i,j_j)$ in \eqref{eq:pullsquare} is the bimodule
\begin{equation}\label{eq:four}
 (a,b)\longmapsto
 \begin{cases}
   \Hom_{\PP_i}(a,b), & i=j,\\
   \Hom_{\cQ}(p_i a,p_j b), & i\ne j .
 \end{cases}
\end{equation}
In particular any localization of a smooth category is smooth.
\end{lemma}
\begin{proof}
Extending the first variable sends $\Hom_\C(-,y)$ to the representable
$\Hom_{\PP_i}(-,j_i y)$. For the second variable, extension of a
covariant functor $F$ along $j_j$ takes the value
$\widehat F(J_{j,*} b)$ at $b\in\PP_j$. Indeed this holds on
corepresentables by adjunction and passes to colimits.
Thus the extension takes the value
$\Hom_{\widehat{\PP}_i}(a,J_iJ_{j,*}b)$. Apply \eqref{eq:cross}.
The calculation for $i=j$ applies to any single localization,
so its extended diagonal is again the diagonal.
\end{proof}

\begin{corollary}\label{cor:mixed}
If the $\PP_i$ are smooth, then $\C$ is smooth if and only if
both mixed bimodules in \eqref{eq:four} are compact.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:detect} to the projections of Lemma~\ref{lem:cover}
first in one variable, then in the other. The two extensions with
$i=j$ are compact by Lemma~\ref{lem:four} and the hypothesis.
\end{proof}
\subsection*{Splitting the periodic diagonal from a single cone}
We now specialize the target in \eqref{eq:pullsquare} to
$\cQ=\cQ_e=\Perf(k[\beta^{\pm1}])$, where $|\beta|=e>0$ is even.
Here are the hypotheses on the two localizations used in the rest
of this section.

\begin{definition}[Complementary bounds]
Put $\sigma_-=-1$ and $\sigma_+=1$. We say that $p_-,p_+$ satisfy
\emph{complementary bounds} if for each $i$ and $x,y\in\PP_i$ the
source of
\[
         H^j\Hom_{\PP_i}(x,y)\longrightarrow H^j\Hom_\cQ(p_i x,p_i y)
\]
is finite dimensional for every $j$, vanishes for $\sigma_i j\ll0$,
and the map is an isomorphism for $\sigma_i j\gg0$.
\end{definition}

These are exactly the two rows of Proposition~\ref{prop:tails}.
The bounds may depend on $x,y$.

\begin{lemma}\label{lem:proper}
Under the complementary bounds the pullback $\C$ is proper.
\end{lemma}
\begin{proof}
In \eqref{eq:pullhom}, $H^j(p_--p_+)$ is an isomorphism for $j\ll0$
because the first summand maps isomorphically and the second
vanishes. For $j\gg0$ the roles reverse. Thus $\Hom_\C(x,y)$
is bounded and degreewise finite.
\end{proof}

For smoothness, fix $i\ne j$. Under the localization
\[
 L=p_i\otimes p_j^\op\colon
 \PP_i\otimes\PP_j^\op\longrightarrow\cQ\otimes\cQ^\op
\]
the mixed bimodule is the restriction of $\Del_\cQ$. Our aim is to
exhibit it as a summand of a compact object. We first construct
that object and then split off the summand after applying $L$.

Choose $x_i\in\PP_i$ and $x_j\in\PP_j$ with nonzero periodic images.
Such objects exist because the images generate $\cQ$ up to summands.
By the complementary bounds, for a sufficiently large positive integer
$r$ invertible in $k$ we can choose maps
\[
 z_a\colon x_a\longrightarrow x_a[e\sigma_a r],\qquad
 p_a(z_a)=\beta^{\sigma_a r}\id_{p_a x_a}\quad (a=i,j).
\]
Their degrees sum to zero. With $x=x_i\otimes x_j^\op$ set
\begin{equation}\label{eq:cone}
       B=\cofib(1-z_i\otimes z_j^\op\colon x\longrightarrow x).
\end{equation}

\begin{lemma}\label{lem:localcone}
The compact object $B$ of \eqref{eq:cone} is local for $\ker L$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:tensorloc} applied twice, it suffices to test maps
from $y_i\otimes y_j^\op$ with $p_i y_i=0$ or $p_j y_j=0$.
The morphism complex from this object to $x$ is
\[
           \Hom_{\PP_i}(y_i,x_i)\otimes_k\Hom_{\PP_j}(x_j,y_j).
\]
At least one factor has bounded cohomology by the complementary bounds.
On that factor the corresponding $z$ acts nilpotently in cohomology
by its nonzero degree. Thus $1-z_i\otimes z_j^\op$ induces an
isomorphism in cohomology. The complex of morphisms to $B$ vanishes.
\end{proof}

\begin{lemma}\label{lem:splitcone}
A shift of $\Del_\cQ$ is a direct summand of $LB$.
\end{lemma}
\begin{proof}
Identify $\cQ\otimes\cQ^\op$ with perfect modules over
$S'=k[\beta_1^{\pm1},\beta_2^{\pm1}]$. Put
$t=\beta_1^{\sigma_i}\beta_2^{\sigma_j}$.
The diagonal is $S'/(1-t)$ since setting $t=1$ identifies the two
variables. By the splitting into free shifts in Lemma~\ref{lem:rank},
$Lx$ is a nonempty finite sum of shifts of $S'$. The map of
\eqref{eq:cone} becomes multiplication by $1-t^r$ on each summand,
which is injective on the graded ring. Finally $1-t$ and
$1+t+\cdots+t^{r-1}$ are comaximal since $r$ is invertible in $k$.
This splits $S'/(1-t)$ off $S'/(1-t^r)$.
\end{proof}

\begin{proposition}[Pullback over the periodic category]\label{prop:glue}
Let $\PP_-,\PP_+$ be smooth and let $p_i\colon\PP_i\to\cQ_e$ be
localizations satisfying the complementary bounds.
Then $\C=\PP_-\times_{\cQ_e}\PP_+$ is smooth and proper.
\end{proposition}
\begin{proof}
Properness is Lemma~\ref{lem:proper}. For each mixed bimodule,
restrict the splitting of Lemma~\ref{lem:splitcone} along $L$.
The restriction of $LB$ is $B$ by Lemma~\ref{lem:localcone}, so a
shift of the mixed bimodule is a summand of a compact object.
Corollary~\ref{cor:mixed} gives smoothness.
\end{proof}
\section{The boundary and the negative groups}\label{sec:kt}

We complete the proof of Theorem~\ref{th:glue}. Idempotent completion
can add objects to $\PP_i$, so \eqref{eq:rank} alone does not
determine the image of $K_0(\PP_i)\to K_0(\cQ_e)$.
We compute $K_{-1}(\C)$ from the localization
$\ker p_-\to\C\xrightarrow{j_+}\PP_+$. This choice allows us to
use d\'evissage for two algebras with $H^0=k$ and no negative
cohomology.

\subsection*{Three fiber sequences for the pullback}
Fix the two objects $U_i\in\D_i$ of Theorem~\ref{th:glue} with
$d_-=1-e$ and $d_+=1+e$. Recall the restriction squares
\eqref{eq:square}, written here with the common periodic category
$\cQ=\cQ_e$.
\[
\begin{array}{ccc}
 \D_i &\xrightarrow{\quad r_i=\Hom(U_i,-)\quad}& \cH_i\\
 {\scriptstyle q_i}\big\downarrow&&\big\downarrow{\scriptstyle \pi_i}\\
 \PP_i&\xrightarrow{\quad p_i\quad}&\cQ
\end{array}
\qquad
\begin{array}{rl}
 R_i&=\End_{\D_i}(U_i),\quad d_i=1\pm e,\\
 \T_i&=\Perf(R_i),\\
 \cH_i&=\{\,\text{right } R_i\text{-modules perfect over }k\,\}.
\end{array}
\]
Both vertical functors have kernel $\T_i$ identified by restriction.
The $p_i$ are localizations by Lemma~\ref{lem:telescope}, since the
Euler images are nonzero. Put
\[
               \C=\PP_-\times_\cQ\PP_+,\qquad
               \mathcal N=\ker(p_-\colon\PP_-\to\cQ).
\]

Let $F$ be a functor to a stable category sending exact sequences
to fiber sequences and zero to zero. The primary example is
nonconnective $K$-theory \cite[\S\S5,9]{BGT}.

\begin{lemma}\label{lem:mv}
Applying $F$ to the pullback square \eqref{eq:pullsquare} gives a
pullback. In particular we have a fiber sequence
\begin{equation}\label{eq:mv}
 F(\C)\xrightarrow{\ (F(j_-),F(j_+))\ } F(\PP_-)\oplus F(\PP_+)
       \xrightarrow{\,F(p_-)-F(p_+)\,} F(\cQ).
\end{equation}
\end{lemma}
\begin{proof}
The horizontal arrows in \eqref{eq:pullsquare} are localizations
and the left projection identifies their kernels by
Lemma~\ref{lem:cover}. Thus $F$ identifies the horizontal fibers.
This is a case of excision as in \cite[Theorem~18]{Tam}.
\end{proof}

\begin{lemma}\label{lem:three}
There are fiber sequences
\begin{equation}\label{eq:three}
 \begin{array}{ccccc}
 F(\mathcal N)&\longrightarrow&F(\D_-)&\xrightarrow{\ F(r_-)\ }&F(\cH_-),\\
 F(\T_+)&\longrightarrow&F(\D_+)&\xrightarrow{\ F(q_+)\ }&F(\PP_+),\\
 F(\mathcal N)&\longrightarrow&F(\C)&\xrightarrow{\ F(j_+)\ }&F(\PP_+).
 \end{array}
\end{equation}
In the first row the identification of the fiber is induced by the
vertical functors of the restriction square.
\end{lemma}
\begin{proof}
For $i=-$ restriction identifies the two vertical fibers $F(\T_-)$.
Thus the square becomes a pullback under $F$, giving
\[
 \fib F(r_-)\xrightarrow{\ \sim\ }\fib F(p_-)\simeq F(\mathcal N).
\]
The second row of
\eqref{eq:three} comes from the quotient by $U_+$. The last row
comes from the projection to $\PP_+$ by Lemma~\ref{lem:cover}.
\end{proof}

\begin{lemma}[Exceptional collections]\label{lem:additive}
If $X_1,\ldots,X_s$ is a full exceptional collection in a proper
category $\D$, then the functors $k\mapsto X_j$ induce
$F(\Perf(k))^{\oplus s}\simeq F(\D)$.
In particular if $\A$ is a retract of $\D$, then $F(\A)$ is a
retract of $F(\Perf(k))^{\oplus s}$.
\end{lemma}
\begin{proof}
The last object $X_s$ spans a copy of $\Perf(k)$.
Projecting $Y$ to the cofiber of $\Hom(X_s,Y)\otimes X_s\to Y$
kills $X_s$ and fixes the earlier objects. This exhibits the
quotient as the subcategory generated by those objects, with a
section given by inclusion. Apply $F$ and induct on $s$. Functors preserve retracts.
\end{proof}

\begin{corollary}\label{cor:three}
If $F$ vanishes on $\Perf(k)$, $\cH_-$ and $\T_+$, it vanishes
on $\C$. The same conclusion holds with $\C^\op$ in place of
$\C$ if $F$ vanishes on the three opposite categories.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:additive}, $F(\D_i)=0$. Use the three rows of
\eqref{eq:three} in order. For the last assertion apply the first
one to $X\mapsto F(X^\op)$, since taking opposites preserves
exact sequences.
\end{proof}

\subsection*{D\'evissage for the two auxiliary algebras}
By Lemma~\ref{lem:residue} the two auxiliary categories are
\begin{equation}\label{eq:aux}
       \cH_-\simeq\Perf(k[u]),\quad |u|=e,\qquad
       \T_+=\Perf(R_+),\quad H^*R_+=k\oplus k[-1-e] .
\end{equation}
In each algebra the unit gives $H^0=k$ and the remaining cohomology
is in positive degrees. This remains true for tensor products and
opposites. The following is the field case of the d\'evissage
theorem of Burklund and Levy.

\begin{lemma}\label{lem:positive}
Let $S$ be an $E_1$-algebra over $k$ with $H^j S=0$ for $j<0$
and $H^0 S=k$ via the unit. Then the free module induces
an equivalence $K(k)\to K(\Perf(S))$.
\end{lemma}
\begin{proof}
Extension of scalars $\Perf(k)\to\Perf(S)$ generates under finite
stable constructions and retracts. It is fully faithful on the
heart of finite-dimensional vector spaces. Indeed
$\Map_S(S,S)$ is the discrete space $k$ by the two hypotheses,
and the same calculation applies to matrices.
Thus \cite[Theorem~1.3]{BL} gives an equivalence on connective
$K$-theory and a bounded $t$-structure on $\Perf(S)$.
Its heart is noetherian by \cite[Lemma~3.12]{BL}.
The negative groups therefore vanish by
\cite[Theorems~1.1 and~1.2]{AGH}.
\end{proof}

\subsection*{Computing both rank images and the entire first negative group}
Write $m_i\ZZ$ for the Euler image of $U_i$ and put
$m=\gcd(m_-,m_+)$. We apply \eqref{eq:three} to $F=K$.

\begin{lemma}\label{lem:negker}
The groups $K_j(\mathcal N)$ vanish for $j<-1$. The boundary
$K_0(\cQ)=\ZZ\to K_{-1}(\mathcal N)$ is surjective with kernel
$m_-\ZZ$.
\end{lemma}
\begin{proof}
In the first row of \eqref{eq:three} the middle and right spectra
are connective by Lemmas~\ref{lem:additive} and~\ref{lem:positive}.
The residue $\kappa$ freely generates $K_0(\cH_-)$ and maps to the
free periodic module, giving $K_0(\cH_-)\simeq K_0(\cQ)$.
The image from $K_0(\D_-)$ is $m_-\ZZ$ by \eqref{eq:rank}.
The first row now gives both assertions, by compatibility with
the boundary for $p_-$.
\end{proof}

\begin{lemma}\label{lem:posquot}
The spectrum $K(\PP_+)$ is connective, and the image of
$K_0(\PP_+)$ in $K_0(\cQ)$ is $m_+\ZZ$.
\end{lemma}
\begin{proof}
In the second row of \eqref{eq:three} the first two spectra are
connective by Lemmas~\ref{lem:positive} and~\ref{lem:additive}.
Hence the third is connective and $K_0(\D_+)\to K_0(\PP_+)$ is
surjective. Apply \eqref{eq:rank}.
\end{proof}

\begin{proposition}\label{prop:exact}
The boundary \eqref{eq:boundary} induces an isomorphism
$\ZZ/m\xrightarrow{\sim} K_{-1}(\C)$. All lower groups vanish.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:negker} the boundary for $p_-$ identifies
$K_{-1}(\mathcal N)$ with $\ZZ/m_-$. In particular the image
from $K_0(\PP_-)$ is $m_-\ZZ$. The last row of \eqref{eq:three}
is the pullback of this localization along $p_+$ by
Lemma~\ref{lem:mv}. It gives
\[
 K_0(\PP_+)\xrightarrow{\, (p_+)_*\bmod m_-\,}
      \ZZ/m_-\longrightarrow K_{-1}(\C)\longrightarrow 0
\]
and vanishing below degree $-1$, since $K(\PP_+)$ is connective.
By Lemma~\ref{lem:posquot} the first image is generated by $m_+$
modulo $m_-$. The cokernel is $\ZZ/m$, and the composite
$\ZZ\to\ZZ/m_-\to K_{-1}(\C)$ is \eqref{eq:boundary} up to sign.
\end{proof}
\subsection*{An integral K\"unneth formula}
It remains to pass to tensor powers. In fact we can tensor with
any small $k$-linear stable category. Put $R=K(k)$, a connective
commutative ring spectrum. We use the exterior product
\begin{equation}\label{eq:extprod}
 \mu_{\A,\B}\colon K(\A)\otimes_R K(\B)\longrightarrow K(\A\otimes\B)
\end{equation}
from the lax symmetric monoidal structure on $K$-theory
\cite[Proposition~5.9]{BGTm}. The product is balanced over $R$
because the tensor product of categories is taken over $k$.
For either variable fixed, both sides send exact sequences to
fiber sequences, by Lemma~\ref{lem:tensorloc} and localization.

\begin{lemma}\label{lem:pairproduct}
The map $\mu_{\C,\C^\op}$ is an equivalence.
\end{lemma}
\begin{proof}
Take $\A$ among $\Perf(k),\cH_-,\T_+$ and $\B$ among their
opposites. By \eqref{eq:aux} the algebras for $\A,\B$ and
$\A\otimes\B$ satisfy Lemma~\ref{lem:positive}. Thus
\eqref{eq:extprod} identifies with $R\otimes_R R\to R$ since
the exterior product takes free modules to the free module.

Apply Corollary~\ref{cor:three} to the cofiber of
\eqref{eq:extprod}, first in the variable $\A$ for each of the
three choices of $\B$. This proves the assertion for $\A=\C$
and all three $\B$. Apply the corollary again in the second
variable to obtain the result for $\B=\C^\op$.
\end{proof}

\begin{lemma}[Testing the exterior product on the diagonal]\label{lem:duality}
Let $\A$ be smooth proper. If the class of its diagonal lies in the
image of $\pi_0\mu_{\A,\A^\op}$, then $\mu_{\A,\B}$ is an equivalence
for every $\B$.
\end{lemma}
\begin{proof}
Smoothness puts the diagonal in $\A\otimes\A^\op$. Properness
gives evaluation $\A^\op\otimes\A\to\Perf(k)$ by $\Hom$.
Inserting the diagonal and then evaluating gives the identity of
$\A$ by Yoneda.

Lift the diagonal class to a map of $R$-modules
$\eta\colon R\to K(\A)\otimes_R K(\A^\op)$. Define
$\nu_\B$ by the composite
\[
 K(\A\otimes\B)\xrightarrow{\ \eta\otimes 1\ }
 K(\A)\otimes_R K(\A^\op)\otimes_R K(\A\otimes\B)
 \xrightarrow{\ 1\otimes\mathrm{ev}\ } K(\A)\otimes_R K(\B),
\]
where the last step uses the exterior product followed by evaluation.
Associativity and the diagonal identity give
$\mu_{\A,\B}\nu_\B\simeq\id$. In the other order, associativity
moves the factor $K(\B)$ outside the evaluation, giving
\[
 \nu_\B\mu_{\A,\B}\simeq
       (\nu_{\Perf(k)}\mu_{\A,\Perf(k)})\otimes_R\id_{K(\B)}.
\]
This too is the identity since the product with $R$ is an equivalence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:glue}]
Take $\lambda_i$ as in \eqref{eq:periodmap}, with $u_-\mapsto\beta$
and $u_+\mapsto\beta^{-1}$. Lemmas~\ref{lem:rank} and~\ref{lem:telescope}
give the rank formula and the localizations. Both $\PP_i$ are smooth
by Lemma~\ref{lem:four}. Proposition~\ref{prop:tails} gives the
complementary bounds, so Proposition~\ref{prop:glue} proves that
$\C$ is smooth and proper. Lemmas~\ref{lem:pairproduct}
and~\ref{lem:duality} give the exterior product assertion.

Consequently $K(\C^{\otimes n})\simeq K(\C)^{\otimes_R n}$.
By Proposition~\ref{prop:exact} the $R$-module $\Sigma K(\C)$ is
connective with $\pi_0=\ZZ/m$. For connective modules over a
connective ring spectrum, tensor products are connective and
$\pi_0$ takes them to tensor products over $\pi_0 R$. Indeed this
follows by taking $\pi_0$ of the two-sided bar construction.
Since $\pi_0 R=\ZZ$, we get
\[
       K_{-n}(\C^{\otimes n})=(\ZZ/m)^{\otimes_\ZZ n}=\ZZ/m
\]
with generator the $n$-fold exterior product of the boundary class
and all lower groups zero.
\end{proof}

\begin{corollary}\label{cor:zeroproduct}
For $m>1$, the diagonal class of $\C$ lifts through
$\pi_0\mu_{\C,\C^\op}$ and lies outside the image of
\[
 K_0(\C)\otimes_\ZZ K_0(\C^\op)\longrightarrow K_0(\C\otimes\C^\op).
\]
\end{corollary}
\begin{proof}
The lift follows from Lemma~\ref{lem:pairproduct}. A class on the
right acts on $K_{-1}(\C)$ by exterior product followed by evaluation,
as in Lemma~\ref{lem:duality}. Each product of degree-zero classes
acts through $K_{-1}(k)=0$. The diagonal acts as the identity on
$\ZZ/m$ by Proposition~\ref{prop:exact}.
\end{proof}
\section{Changing scalars over \texorpdfstring{$\Perf(B\GG_m)$}{Perf(BGm)}}\label{sec:scalars}

Having proved Theorem~\ref{th:glue}, we turn to
Proposition~\ref{prop:input}. In part~\textup{(i)} we will obtain
both spherical objects from a single object in a graded category.
We first prove the general change of scalars result,
Theorem~\ref{th:change}. The key step is to transport an
adjunction so that we can compute both morphisms and their
composition after changing scalars.

\subsection*{The grading category and its actions}
An object of $\Perf(B\GG_m)$ is a perfect $k$-module with a
weight grading. Let $\xi\in\Perf(B\GG_m)$ be the line $k$ in
cohomological degree zero with $\GG_m$ acting by its standard
character. Its $j$-th tensor power $\xi^j$ has weight $j$,
where negative powers use the dual. Each object is a finite
sum $\bigoplus_j V_j\otimes\xi^j$ with $V_j\in\Perf(k)$.
Write $V\{j\}=V\otimes\xi^j$ for a shift of weight and $V[j]$
for a shift of cohomological degree.

\begin{definition}[The right module for a change of degree]\label{def:change}
For $r\in\ZZ$ let $\Perf(k)_r$ denote $\Perf(k)$ with the right
$\Perf(B\GG_m)$-action
\begin{equation}\label{eq:action}
           W\cdot(V\otimes\xi^j)=(W\otimes_k V)[rj].
\end{equation}
For a left $\Perf(B\GG_m)$-module category $\E$ put
\[
                 \E_r=\Perf(k)_r\otimes_{\Perf(B\GG_m)}\E,\qquad
                 X_r=k\otimes_{\Perf(B\GG_m)} X\quad (X\in\E).
\]
\end{definition}

The action \eqref{eq:action} is $W\cdot a=W\otimes_k s_r(a)$
for the $k$-linear monoidal functor
\[
      s_r\colon\Perf(B\GG_m)\longrightarrow\Perf(k),\qquad
      \bigoplus_j V_j\otimes\xi^j\longmapsto\bigoplus_j V_j[rj].
\]
To specify its tensor structure, take the tensor powers of the
invertible $k$-module $k[r]$. They give coherent equivalences
$k[ri]\otimes_k k[rj]\simeq k[r(i+j)]$. Indeed $\ZZ\simeq\Omega S^1$
is the free grouplike $E_1$-space on one generator, so choosing
$k[r]$ in the space of invertible $k$-modules specifies these
powers with their multiplication. Extend by $k$-linearity and
finite sums. For $r=0$ this gives pullback along the trivial torsor.

The functor $s_r$ is symmetric monoidal precisely when $r$ is even
or $\operatorname{char}k=2$. It suffices to check symmetry on
the lines $\xi^i,\xi^j$, since the tensor structure extends
$k$-linearly from these lines. Under the multiplication above
their switch acts by $1$, while the switch of $k[ri]$ and $k[rj]$
acts by $(-1)^{r^2ij}$. This proves the assertion, since the
spaces of equivalences between shifted lines are discrete.
For Theorem~\ref{th:change} we need only the right module
structure \eqref{eq:action}.

\subsection*{Why the composition pairing is preserved}
Let $\E$ be a small stable left $\Perf(B\GG_m)$-module category
with graded morphism objects $H(X,Y)\in\Perf(B\GG_m)$ as in
Theorem~\ref{th:change}. For $X\in\E$ the functor
\[
      F_X\colon\Perf(B\GG_m)\longrightarrow\E,\quad a\longmapsto a\otimes X
\]
has right adjoint $H_X(Y)=H(X,Y)$. Indeed, the adjunction
\begin{equation}\label{eq:internal}
          \Hom_{\Perf(B\GG_m)}(a,H(X,Y))\simeq\Hom_\E(a\otimes X,Y).
\end{equation}
holds for $a=\xi^j$ by the definition of the weight-$j$
component. It follows for every $a$ by $k$-linearity and finite
sums. This characterizes $H(X,Y)$ as the relative morphism
object. Its weight-zero part is $\Hom_\E(X,Y)$.

\begin{lemma}\label{lem:adj}
The adjunction $F_X\dashv H_X$ is $\Perf(B\GG_m)$-linear.
Let $s\colon\Perf(B\GG_m)\to\B$ be an exact $k$-linear monoidal
functor to a small stable monoidal category with exact $k$-bilinear
tensor product. Give $\B$ the right action $b\cdot a=b\otimes s(a)$.
Put $\E_s=\B\otimes_{\Perf(B\GG_m)}\E$ and write $X_s$ for the
image of $(\one_\B,X)$ in $\E_s$.
There is a natural equivalence
\begin{equation}\label{eq:transfer}
          H_{\B}(X_s,Y_s)\simeq s(H(X,Y))
\end{equation}
of relative morphism objects in $\B$, compatible with composition.
\end{lemma}
\begin{proof}
Every $a\in\Perf(B\GG_m)$ is dualizable. Moving $a^\vee$ across
\eqref{eq:internal} gives $a\otimes H_X(Y)\simeq H_X(a\otimes Y)$.
These are the projection maps of the right adjoint, hence give the
linear adjunction \cite[Proposition~4.9(3)]{HSS}, applied on
Ind-completions and restricted to the given subcategories.

Tensor the adjunction on the left by $\B$ over $\Perf(B\GG_m)$. To see why
this preserves the unit and counit, view a linear natural
transformation as a linear functor into the arrow category of
its target, with pointwise action. Tensoring such a functor and
evaluating the arrows pointwise uses the balanced functor
\[
 \B\otimes_{\Perf(B\GG_m)}\operatorname{Fun}([1],\E)
      \longrightarrow \operatorname{Fun}([1],\B\otimes_{\Perf(B\GG_m)}\E).
\]
The same construction for all finite strings of arrows respects
composition and hence the triangle identities.

The new left adjoint sends $b$ to $b\otimes X_s$, and the right adjoint
sends $Y_s$ to $\one_\B\otimes_{\Perf(B\GG_m)} H_X(Y)=s(H_X(Y))$. This proves
\eqref{eq:transfer}. The evaluation maps are the counits of these
adjunctions. Composition is adjoint to two successive evaluations,
so it too is preserved, with the factors in their given order.
\end{proof}

We will use the generation property of the relative tensor product.
For $\B$ as in Lemma~\ref{lem:adj}, its two-sided bar construction gives
\[
 \B\otimes_{\Perf(B\GG_m)}\E
 \simeq\colim_{[n]\in\Delta^\op}
       \bigl(\B\otimes\Perf(B\GG_m)^{\otimes n}\otimes\E\bigr)
\]
in small idempotent-complete $k$-linear stable categories.
The images of the terms generate the colimit under finite stable
constructions and retracts. Each term maps to it through the term
in degree zero, which is generated by elementary tensors $b\otimes X$.
For $\B=\Perf(k)_r$ it therefore suffices to take $k\otimes X=X_r$.

\begin{proof}[Proof of Theorem~\ref{th:change}]
Recall that $H(U,U)=k\oplus\xi^c[-q]$. For $c\ne0$
its weight-zero part is $k$, so $U$ is exceptional.
Applying $s_r$ identifies $\End_{\E_r}(U_r)$ with
$k\oplus k[rc-q]$ by Lemma~\ref{lem:adj}.
Under this identification the image of \eqref{eq:relative} is
composition followed by projection to $k[rc-q]$.

In general a perfect pairing
$P\otimes Q\to L$ with $L$ invertible identifies $P$ with
$L\otimes Q^\vee$, with pairing given by
$L\otimes Q^\vee\otimes Q\to L$. An associative monoidal functor
preserves this description, since the triangle identities for
duality use no switch of factors. Thus the pairing is perfect
on $X_r$ for every $X$.
The objects $X_r$ generate $\E_r$ under finite stable constructions
and retracts. Their morphism objects are perfect by
\eqref{eq:transfer}, so $\E_r$ is proper and the pairing is perfect
for every object.
\end{proof}

\subsection*{Exceptional generators after a change of scalars}
We now use the same generation property to obtain a full
exceptional collection after changing scalars.

\begin{lemma}\label{lem:generators}
Suppose $P_1,\ldots,P_h$ generate $\E$ as a $\Perf(B\GG_m)$-module under
finite stable constructions and retracts, with
$H(P_i,P_i)=k$ via the unit and $H(P_j,P_i)=0$ for $j>i$.
Then $(P_1)_r,\ldots,(P_h)_r$ form a full exceptional collection
in $\E_r$. The category $\E_r$ is smooth and proper.
\end{lemma}
\begin{proof}
The generation assertion follows from balancing and generation by
elementary tensors. Lemma~\ref{lem:adj} gives exceptionality,
semiorthogonality and properness on the generators.
For smoothness write $Q_i=(P_i)_r$. Starting with the identity
functor $T$, replace $T(X)$ by the cofiber of
\[
            \Hom(Q_i,T(X))\otimes Q_i\longrightarrow T(X)
\]
for $i=h,\ldots,1$ in order. The last functor is zero, since the
result is right orthogonal to every $Q_i$. The successive sources
are perfect bimodules. Indeed this holds for the first source by
representability, and then inductively since evaluating a perfect
bimodule at $Q_i$ gives a perfect module by properness. Thus the
diagonal is perfect as well.
\end{proof}
\section{Projecting an exceptional cycle to a spherical object}\label{sec:cycle}

For Proposition~\ref{prop:input}(ii) we will need a second way
to construct the positive-dimensional spherical object. This section
is independent of the construction by quivers. We show that a
cycle of $\ell$ exceptional objects with
successive arrows in degree three gives a $(2\ell+1)$-spherical
object in a smaller category. We also compute its Euler pairing.

\subsection*{The cycle and its orthogonal subcategory}
Let $\E$ be a smooth proper category and let $\ell\ge2$.
We use the following case of the exceptional cycles of
Broomhead, Pauksztello and Ploog \cite[Definition~3.2]{BPP}.

\begin{definition}[Exceptional cycle with arrows in degree three]\label{def:cycle}
A sequence $G_0,\ldots,G_{\ell-1}$ indexed cyclically is such a cycle
if
\[
 \Hom_\E(G_i,G_j)\simeq
 \begin{cases}
      k & j=i,\\
      k[-3] & j=i+1,\\
      0 & \text{otherwise},
 \end{cases}
\]
with the unit giving the first identification, and if for each $i$
composition gives a perfect pairing
\begin{equation}\label{eq:cycpair}
       \Hom_\E(X,G_{i+1})\otimes_k\Hom_\E(G_i,X)
              \longrightarrow\Hom_\E(G_i,G_{i+1})\simeq k[-3]
\end{equation}
for all $X\in\E$.
\end{definition}

Let $\D$ be the right orthogonal to $G_1,\ldots,G_{\ell-1}$,
\[
     \D=\{X\in\E\mid \Hom_\E(G_i,X)=0\text{ for }1\le i\le\ell-1\}.
\]
The object $G_0$ need not itself lie in $\D$.
We describe its projection explicitly.

\begin{lemma}\label{lem:projection}
The inclusion $\D\to\E$ has a left adjoint $L$ which exhibits
$\D$ as the quotient by $\thick(G_1,\ldots,G_{\ell-1})$.
In particular $\D$ is smooth proper and a retract of $\E$.
\end{lemma}
\begin{proof}
Define $L_i$ by the cofiber sequence
\begin{equation}\label{eq:mutation}
 \Hom_\E(G_i,Y)\otimes_k G_i\xrightarrow{\ \mathrm{ev}\ }Y
       \longrightarrow L_iY,\qquad L=L_1\circ\cdots\circ L_{\ell-1}.
\end{equation}
Thus we apply $L_{\ell-1}$ first. By exceptionality $\Hom(G_i,L_iY)=0$.
Orthogonality to $G_j$ for $j>i$ is preserved since
$\Hom(G_j,G_i)=0$. Each step preserves morphisms into any $X\in\D$,
which proves the adjunction. The procedure kills each $G_i$ for
$i>0$ and the cofiber of $Y\to LY$ belongs to their thick closure.
This proves the quotient claim. Properness follows by inclusion,
smoothness by Lemma~\ref{lem:four}, and $L$ restricts to the identity
on $\D$.
\end{proof}

\subsection*{The shifts contributed by projection}
To compute $H=LG_0$, put $H_0=G_0$ and
$H_a=L_{\ell-a}H_{a-1}$ for $1\le a<\ell$. Thus $H_{\ell-1}=H$.

\begin{lemma}\label{lem:shifts}
For $1\le a\le\ell-1$ there is a cofiber sequence
\begin{equation}\label{eq:filtration}
                H_{a-1}\longrightarrow H_a
                      \longrightarrow G_{\ell-a}[-2a].
\end{equation}
\end{lemma}
\begin{proof}
For $a=1$ the source of \eqref{eq:mutation} is $G_{\ell-1}[-3]$.
For $a>1$, among the preceding factors of $H_{a-1}$ the only one
receiving maps from $G_{\ell-a}$ is $G_{\ell-a+1}[-2(a-1)]$.
Thus $\Hom(G_{\ell-a},H_{a-1})=k[-3-2(a-1)]$. Taking the
cofiber of evaluation adds one to the shift of its source.
\end{proof}

Denote by $u\colon G_0\to H$ the composite and by
$v\colon H\to G_1[-2(\ell-1)]$ the last quotient in
\eqref{eq:filtration}. Together these two maps give the trace.

\begin{proposition}\label{prop:project}
The object $H$ is $(2\ell+1)$-spherical in $\D$. For every $Y\in\E$,
\begin{equation}\label{eq:cyceuler}
               \chi_\D(H,LY)=\sum_{i=0}^{\ell-1}\chi_\E(G_i,Y).
\end{equation}
\end{proposition}
\begin{proof}
For $X\in\D$, precomposition with $u$ and postcomposition with $v$
give equivalences
\[
 \Hom(H,X)\simeq\Hom(G_0,X),\qquad
 \Hom(X,H)\simeq\Hom(X,G_1)[-2(\ell-1)] .
\]
The first is adjunction. For the second, the pairing
\eqref{eq:cycpair} gives $\Hom(X,G_j)=0$ for $j\ne1$.
Apply \eqref{eq:filtration}. Thus composition against the trace
\[
    \End(H)\longrightarrow\Hom(G_0,G_1)[-2(\ell-1)]
       \simeq k[-2\ell-1],\qquad f\longmapsto vfu ,
\]
is perfect by \eqref{eq:cycpair} for $i=0$.
Applying $\Hom(G_0,-)$ to the filtration leaves only the first and
last factors. Hence $\End(H)\simeq\Hom(G_0,H)$ has a unit in degree
zero, a line in degree $2\ell+1$, and no other cohomology.

Finally all shifts in \eqref{eq:filtration} are even, so
$[H]=\sum_i[G_i]$ in $K_0(\E)$. Pairing this sum with any $G_j$
gives $1-1=0$. We may therefore replace $LY$ by $Y$ in the second
variable, by Lemma~\ref{lem:projection}. This proves \eqref{eq:cyceuler}.
\end{proof}
\subsection*{How reduction of the weights produces a cycle}
We return to the left $\Perf(B\GG_m)$-module category of
Section~\ref{sec:scalars}, now denoted by $\M$. Write $H$ for
its relative morphism objects. Suppose the hypotheses of
Theorem~\ref{th:change} and Lemma~\ref{lem:generators} hold,
with generators $P_1,\ldots,P_h$ and trace line $\xi^c[-3]$ for $c\ge3$.

Set $\ell=c-1$. Pullback along $B\mu_\ell\to B\GG_m$ reduces weights
modulo $\ell$ by the formula
\[
 s\colon\Perf(B\GG_m)\longrightarrow\Perf(B\mu_\ell),\qquad
 s(V)_{\bar j}=\bigoplus_{n\equiv j\bmod\ell} V_n .
\]
Indeed the Hopf algebra of a diagonalizable group
has its characters as a basis of group-like elements. A coaction
therefore splits a vector space into its character spaces. Taking a
character component is exact, so the same description holds for
perfect objects by their finite Postnikov filtrations. In particular
this works when the characteristic divides $\ell$. The object
$\bar\xi=s(\xi)\in\Perf(B\mu_\ell)$ is the line of weight one
modulo $\ell$ in cohomological degree zero.

\begin{proposition}\label{prop:colors}
Let $\E=\Perf(B\mu_\ell)\otimes_{\Perf(B\GG_m)}\M$ and write
$X_s$ for the image of $X\in\M$ under this change of scalars.
The objects
\[
            G_j=\bar\xi^{-j}\otimes U_s\qquad (j\in\ZZ/\ell)
\]
form an exceptional cycle with arrows in degree three.
The objects $\bar\xi^a\otimes(P_i)_s$ form a full exceptional
collection ordered by $i$, with arbitrary order within a fixed $i$.
For any one of them, denoted by $P$, we have
\begin{equation}\label{eq:colorchi}
       \sum_{j\in\ZZ/\ell}\chi_\E(G_j,P)
           =-\chi_k\big(s_0 H(P_i,U)\big),
\end{equation}
where $\chi_k$ denotes the Euler characteristic of a perfect
$k$-module.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:adj} the relative morphism objects in $\E$
are obtained by grouping together the weights in each residue class.
Ordinary morphisms take the component of weight zero. This proves
the assertion on the collection by the proof of
Lemma~\ref{lem:generators}. The same proof gives smoothness and
properness.

In particular $\Hom_\E(G_j,G_l)=s(H(U,U))_{\overline{l-j}}$.
The unit contributes for $l=j$ and the degree-three line for
$l=j+1$ since $c\equiv1\bmod\ell$.
For $X=P$, the two factors in \eqref{eq:cycpair} take complementary
residue classes in \eqref{eq:relative}. Thus the pairing is perfect.
By generation it is perfect for every $X$.

Finally summing over $j$ takes each weight of $H(U,P_i)$ once.
The duality \eqref{eq:relative} shifts by three and $s_0$ forgets
the weights. This gives the minus sign in \eqref{eq:colorchi}.
\end{proof}
\section{Background on critical representations}\label{sec:background}

We now turn to the construction common to both parts of
Proposition~\ref{prop:input}. Theorem~\ref{th:quiver} will produce
the graded category and its distinguished object from a quiver
representation. Here we describe the conditions on that representation.

A potential on a quiver gives a polynomial on the space of its
representations. We recall how to find its critical points and how
to test whether they admit first-order deformations up to change
of basis. The test will also apply to the more general relations
needed in characteristic two. Everything in this section concerns
ordinary finite-dimensional vector spaces over the field $k$.

\subsection*{The space of representations of a quiver}
Let $Q$ be a finite directed graph with vertices $Q_0$ and arrows
$Q_1$. Write $s(a),t(a)$ for the source and target of an arrow $a$.
The path algebra $kQ$ has the paths as a basis, including the
length-zero path $e_i$ at each vertex $i$. We write products in
the order of composition of maps, so $ba$ traverses $a$ first.
A product of incompatible paths is zero. Put
$S=\bigoplus_{i\in Q_0}ke_i$.

\begin{definition}[Representation]
Fix finite-dimensional spaces $V_i$ with $V=\bigoplus_i V_i\ne0$.
A \emph{representation} of $Q$ on these spaces is a point $\rho$ of
\[
             E=\bigoplus_{a\in Q_1}\Hom_k(V_{s(a)},V_{t(a)}).
\]
Thus $\rho(a)$ is a matrix for each arrow once bases are chosen.
We evaluate paths by matrix multiplication, with $\rho(e_i)$
the projection to $V_i$. A \emph{relation} $f=0$ for $f\in kQ$
imposes the matrix equation $\rho(f)=0$.
\end{definition}

The matrix trace identifies $E^\vee$ with the space of matrices
on the reversed arrows. Explicitly, for $D\in E^\vee$ and $B\in E$,
\begin{equation}\label{eq:trmatrix}
        \langle D,B\rangle=\sum_a\Tr(D_a B_a),\qquad
                  D_a\colon V_{t(a)}\to V_{s(a)} .
\end{equation}
This is a perfect pairing in every characteristic, since the matrix
units in transposed positions are dual to one another.

\subsection*{From a potential to its critical equations}
A cycle gives a polynomial on $E$ by taking the trace of its matrix
product. Cyclically rotating the factors does not change this trace,
even when the individual matrices are rectangular.

\begin{definition}[Potential and cyclic derivative]
A \emph{potential} $W$ is a finite linear combination of cycles
up to cyclic rotation. Its \emph{cyclic derivative} at $a$ is
defined on a cycle $w$ by
\[
                  \partial_a w=\sum_{w=uav}vu .
\]
Each occurrence of $a$ gives one summand, a path from $t(a)$ to
$s(a)$. For two loops $a,b$ at the same vertex, for instance,
$\partial_a(ba^2)=ab+ba$ and $\partial_a(a^4)=4a^3$.
\end{definition}

\begin{definition}[Critical representation]
Write $\Tr W$ for the polynomial on $E$ obtained by taking the
traces of the cycles in $W$. A representation $\rho$ is
\emph{critical for $W$} if the differential of $\Tr W$ at $\rho$
vanishes. Equivalently, for every variation $B\in E$,
\[
         (\Tr W)(\rho+t B)=(\Tr W)(\rho)\quad\text{in }k[t]/(t^2).
\]
We use this definition also over finite fields.
\end{definition}

\begin{lemma}\label{lem:criticalequations}
A representation is critical for $W$ if and only if
$\rho(\partial_a W)=0$ for every arrow $a$.
\end{lemma}
\begin{proof}
Varying the indicated occurrence in $uav$ gives
$\Tr(\rho(u)B_a\rho(v))=\Tr(\rho(vu)B_a)$.
Summing over occurrences gives
\[
         d(\Tr W)_\rho(B)=\sum_a\Tr(\rho(\partial_a W)B_a).
\]
Apply the perfect pairing \eqref{eq:trmatrix}.
\end{proof}

\subsection*{How hyperpotentials extend cyclic derivatives}
The cyclic derivatives $f_a=\partial_a W$ satisfy
$\sum_a(af_a-f_a a)=0$, since each rotation of a cycle occurs
twice with opposite signs. Following Ladkani \cite[p.~2]{La},
we may impose this identity directly.

\begin{definition}[Hyperpotential]
A \emph{hyperpotential} is a family $f=(f_a)_{a\in Q_1}$ satisfying
\begin{equation}\label{eq:hyper}
        f_a\in e_{s(a)}kQ e_{t(a)},\qquad
        \sum_a(af_a-f_a a)=0 .
\end{equation}
We use finite sums of paths. A solution of its relations is a
representation satisfying $\rho(f_a)=0$ for every $a$.
\end{definition}

For example, on a single loop $y$ one can take $f_y=y^3$.
In characteristic two this is impossible as a cyclic derivative,
since the only word that could contribute $y^3$ is $y^4$ and
$\partial_y(y^4)=0$. In any quiver we can add $y^3$ to the
relation at a loop $y$ without changing \eqref{eq:hyper}.

\subsection*{First-order deformations modulo change of basis}
Fix a solution $\rho$ of the relations of a hyperpotential $f$.
A first-order deformation is a representation $\rho+t B$ satisfying
the same equations modulo $t^2$. Every change of basis equal to
the identity modulo $t$ produces such a deformation. We want to
know when these account for all of them.

\begin{definition}[Linearization and rigidity]
Write $J\colon E\to E^\vee$ for the linearization of the relations,
so that $J(B)_a$ is the coefficient of $t$ in $(\rho+t B)(f_a)$.
Put $\mathfrak g=\End_S(V)=\bigoplus_i\End_k(V_i)$ and define
\[
       \delta\colon\mathfrak g\to E,\qquad
       \delta(A)_a=A_{t(a)}\rho(a)-\rho(a)A_{s(a)} .
\]
The representation is \emph{rigid} if every first-order deformation
comes from a change of basis $1+tA$.
\end{definition}

\begin{lemma}\label{lem:linear}
There is a complex
\begin{equation}\label{eq:linear}
  \mathfrak g\xrightarrow{\ \delta\ } E
  \xrightarrow{\ J\ } E^\vee
  \xrightarrow{\ \delta^\vee\ }\mathfrak g^\vee .
\end{equation}
The endomorphisms of $\rho$ form $\ker\delta$, and rigidity is
equivalent to $\ker J=\im\delta$.
\end{lemma}
\begin{proof}
A tuple of endomorphisms commutes with the arrow maps precisely
when it lies in $\ker\delta$. Changing basis by $1+tA$ replaces
$\rho$ by $\rho+t\delta(A)$. The variations preserving the equations
form $\ker J$, giving $J\delta=0$ and the rigidity criterion.
Linearizing \eqref{eq:hyper} gives $\sum_a[\rho(a),J(B)_a]=0$
since $\rho(f_a)=0$. By \eqref{eq:trmatrix} this is
$\delta^\vee J(B)=0$.
\end{proof}

\begin{corollary}[Testing rigidity on a slice]\label{cor:slice}
Let $T$ be any vector space complement to $\im\delta$ in $E$.
Then $\rho$ is rigid if and only if the form
\[
                  (B,B')\longmapsto\langle J(B),B'\rangle
\]
is nonsingular on $T$. For a critical representation of a potential
this is the restriction of the Hessian of $\Tr W$ to $T$.
\end{corollary}
\begin{proof}
By \eqref{eq:linear} the form vanishes on $\im\delta$ in either
variable. Thus its left kernel on $T$ is $\ker J\cap T$.
For $f_a=\partial_a W$, differentiate the formula in the proof of
Lemma~\ref{lem:criticalequations}.
\end{proof}

\begin{example}[A critical point with a nontrivial orbit]\label{ex:mult}
Take $p\colon 1\to2$, $q\colon 2\to1$ and a loop $h$ at $2$.
The potential $W=h(pq-e_2)$ uses $h$ as a multiplier imposing
$pq=e_2$. In dimension vector $(1,1)$ the three critical equations
in the order $p,q,h$ are
\[
                 qh=0,\qquad hp=0,\qquad pq-1=0 .
\]
At $(p,q,h)=(1,1,0)$, variations $(u,v,w)$ give
\[
             J(u,v,w)=(w,w,u+v),\qquad
             \delta(a,b)=(b-a,a-b,0).
\]
The Hessian is singular on the full space. Its kernel consists
precisely of the changes of basis $(u,-u,0)$, so the point is
rigid. Fixing $p=1$ gives a slice on which the Hessian pairs
the two remaining coordinates $v,w$.
\end{example}
\section{Maps of modules after imposing a relation}\label{sec:actions}

To construct the graded category of Theorem~\ref{th:change} we
will use two algebras. A module over $T_B(P)$ is a $B$-module with
an action of a bimodule $P$. A module over the pushout $B/\!/f$
of \eqref{eq:kill} is a $B$-module with a nullhomotopy of the
action of a relation $f\colon P\to B$.
We compute morphisms of modules in both cases.

\subsection*{Free algebras relative to a given algebra}
Work in a presentable stable symmetric monoidal $k$-linear category
with tensor product preserving colimits in each variable. Our examples
are ordinary, graded and filtered $k$-modules with a weight grading.
We use $E_1$-algebras and left modules. Write $H_B(X,Y)$ for the
morphism object with $H_B(X,Y)_j=\Hom_B(X\{j\},Y)$, preserving
the filtration if present.

Let $B$ be an algebra and $P$ a $B$-bimodule. Write $T_B(P)$ for
the free algebra under $B$ on $P$. Thus a map from $T_B(P)$ to
an algebra $C$ under $B$ is a $B$-bimodule map $P\to C$.
The left adjoint defining $T_B$ exists since restriction to
bimodules is accessible and preserves limits.

\begin{lemma}\label{lem:relativefree}
Multiplication gives an equivalence of $B$-bimodules
\[
            \bigoplus_{n\ge0} P^{\otimes_B n}\xrightarrow{\ \sim\ }T_B(P),
                \qquad P^{\otimes_B 0}=B .
\]
\end{lemma}
\begin{proof}
Write $T$ for the ordinary free algebra functor.
First let $P=B\otimes V\otimes B$. Then $T_B(P)=B\amalg T(V)$
by the universal property. If $B=T(W)$, this is $T(W\oplus V)$.
Group its words by the number of occurrences of $V$ using
\cite[Proposition~4.1.1.18]{HA}. The summand with $n$ occurrences
is exactly $P^{\otimes_B n}$.

This proves the induced case for every $B$ by writing $B$ as a
geometric realization of free algebras. With $B$ now fixed, write
$P$ as a geometric realization of free bimodules to conclude.
Indeed both sides preserve these realizations. Forgetful functors
for algebras and bimodules create geometric realizations, and
finite tensor products preserve them jointly by siftedness. In
both reductions we use the simplicial object obtained by iterating
the free-forgetful adjunction. Its augmentation is split after
forgetting by the unit of the adjunction.
\end{proof}

\subsection*{A map between two free actions}

\begin{lemma}\label{lem:freemaps}
A $T_B(P)$-module is a $B$-module $X$ with a $B$-linear map
$\mu_X\colon P\otimes_B X\to X$. For two such modules there is a
fiber sequence
\begin{equation}\label{eq:freehom}
 H_{T_B(P)}(X,Y)\longrightarrow H_B(X,Y)
    \xrightarrow{\ \gamma\ } H_B(P\otimes_B X,Y),
 \qquad \gamma(t)=t\mu_X-\mu_Y(1\otimes t).
\end{equation}
\end{lemma}
\begin{proof}
A module structure extending the $B$-action is a map under $B$
to the endomorphism algebra of $X$. By freeness this amounts to
a bimodule map $P\to\End(X)$, equivalently a $B$-linear map
$P\otimes_B X\to X$. Apply the same description to an arrow
$t\colon X\to Y$ in $B$-modules. An action on the arrow with the
given endpoint actions is a commutative square, including a homotopy
$t\mu_X\simeq\mu_Y(1\otimes t)$. This computes the space of maps
of modules as the fiber of the difference.

For the formula on morphism objects, replace $X$ by
$K\otimes_k X\{j\}$ for a variable $k$-module $K$ and weight $j$.
The same square computes maps out of $K$ into the weight-$j$
component of \eqref{eq:freehom}. Now apply Yoneda. Here and below
the description of actions by endomorphism algebras
\cite[Corollary~4.7.1.41]{HA} applies also to diagrams. The tensor
action on diagrams is pointwise and has internal morphism objects
by presentability.
\end{proof}

We next compute the effect of polynomial substitution on \eqref{eq:freehom}.

\begin{lemma}\label{lem:word}
Let $v\colon P'\to T_B(P)$ be a bimodule map. Restriction along the
induced map $T_B(P')\to T_B(P)$ acts on the suspended fibers over
$H_B(X,Y)$ in \eqref{eq:freehom} by
\[
 D_v\colon H_B(P\otimes_B X,Y)\longrightarrow H_B(P'\otimes_B X,Y).
\]
Then $D_v(b)=\widetilde b\circ(v\otimes 1_X)$, where
$\widetilde b\colon T_B(P)\otimes_B X\to Y$ is given on each summand by
\[
 \widetilde b\big|_{P^{\otimes_B n}\otimes_B X}
 =\sum_{i+j=n-1}
 \mu_Y^{(i)}(1^{\otimes i}\otimes b)
 (1^{\otimes(i+1)}\otimes\mu_X^{(j)}).
\]
Here $\mu_Z^{(i)}$ is iterated action over $B$, with $\mu_Z^{(0)}=\id_Z$.
The $j$ letters to the right of $b$ act on $X$ and the $i$ to its left on $Y$.
\end{lemma}
\begin{proof}
The fiber records loops $b$ at zero in maps $P\otimes_B X\to Y$.
For two letters, pasting the two action squares gives
\[
               b(\id_P\otimes\mu_X)+\mu_Y(\id_P\otimes b),
\]
since concatenation of loops is addition. Iteration gives the
formula on each summand, with the constant loop for $n=0$.
Precompose with $v\otimes1$. This calculation is natural in the
test object $K$ and weight $j$ used above, with permutations
given by the ambient symmetry.
\end{proof}

\subsection*{A specified nullhomotopy}
Let $f\colon P\to B$ be a bimodule map. Write $\widetilde f$ and
$\epsilon$ for the maps $T_B(P)\to B$ restricting to $f$ and zero
on $P$, respectively. Both restrict to the identity on $B$.
Define $B/\!/f$ to be the pushout in $E_1$-algebras under $B$,
\begin{equation}\label{eq:kill}
 B\xleftarrow{\ \widetilde f\ } T_B(P)\xrightarrow{\ \epsilon\ }B,
 \qquad B/\!/f:=B\amalg_{T_B(P)} B .
\end{equation}

\begin{lemma}\label{lem:killmaps}
A $B/\!/f$-module is a $B$-module $X$ with a nullhomotopy of
$P\otimes_B X\xrightarrow{f\otimes1}X$. For two such modules
there is a natural fiber sequence
\begin{equation}\label{eq:killhom}
 H_{B/\!/f}(X,Y)\longrightarrow H_B(X,Y)
             \xrightarrow{\ \omega\ } H_B(P\otimes_B X,Y)[-1].
\end{equation}
The second arrow measures compatibility with the chosen
nullhomotopies. For $f=0$, the algebra is $T_B(P[1])$ and
\eqref{eq:killhom} is the free action formula.
\end{lemma}
\begin{proof}
Restriction along $\widetilde f$ and $\epsilon$ gives a pullback
\[
 \operatorname{LMod}_{B/\!/f}
 \simeq\operatorname{LMod}_B
 \times_{\operatorname{LMod}_{T_B(P)}}\operatorname{LMod}_B .
\]
Indeed actions on a diagram of $B$-modules are maps into its
endomorphism algebra. Mapping out of \eqref{eq:kill} gives a
pullback, so the two actions of $P$ are identified by a path.

Identify both restrictions with the zero $P$-action using these
paths. Lemma~\ref{lem:freemaps} gives
\[
 H_{T_B(P)}(X,Y)\simeq H_B(X,Y)\oplus H_B(P\otimes_B X,Y)[-1].
\]
The two maps from $H_B(X,Y)$ are
sections of the first projection. Their pullback is the fiber of
the difference of their second components, proving
\eqref{eq:killhom}. Finally a nullhomotopy of the zero map is a
map out of the suspension, which proves the last assertion.
\end{proof}

\begin{remark}\label{rem:restriction}
For $a\colon P'\to P$, restriction along $B/\!/(fa)\to B/\!/f$
takes \eqref{eq:killhom} for $f$ to that for $fa$. If
$P=B\otimes_S D\otimes_S B$ for $S\to B$, adjunction gives
\[
 B/\!/f\simeq B\amalg_{T_S(D)}S,\qquad
 H_B(P\otimes_B X,Y)\simeq H_S(D\otimes_S X,Y).
\]
The pushout uses $f|_D$ and the augmentation.
\end{remark}

\begin{lemma}\label{lem:obstructionword}
In Remark~\ref{rem:restriction} let $B=T_S(W)$ and $v=f|_D$.
On the fiber of $H_B(X,Y)\to H_S(X,Y)$ the map $\omega$ in
\eqref{eq:killhom} is $D_v[-1]$ up to sign.
\end{lemma}
\begin{proof}
The pushout $B\amalg_{T_S(D)}S$ gives
\[
 H_{B/\!/f}(X,Y)\simeq H_B(X,Y)\times_{H_{T_S(D)}(X,Y)}H_S(X,Y).
\]
Take fibers over $H_S(X,Y)$. The second source becomes zero,
leaving restriction from the fiber for $W$ to that for $D$.
This is $D_v[-1]$ by Lemma~\ref{lem:word}. The chosen paths of
actions on $X,Y$ do not change this identification. They lie over
the identities of the $S$-modules, and for $t=0$ both terms
of $\gamma(t)$ in \eqref{eq:freehom} are zero throughout.
\end{proof}
\ifdim\dimexpr\pagegoal-\pagetotal\relax<31\baselineskip\newpage\fi
\section{A filtered algebra and its distinguished module}\label{sec:tan}

We now construct the graded category and the object required in
Theorem~\ref{th:change}. We start with a rigid representation
as in Section~\ref{sec:background}. Its vertex spaces will
determine the Euler images, and the weights of the relations
will determine the trace line.

\begin{mainthm}[A relative spherical object]\label{th:quiver}
Let $k$ be a field and $Q$ a finite quiver without isolated
vertices. Give each arrow $a$ an integer weight $w(a)$, additive
along paths. Fix $c\in\ZZ$. For each $a$ let $f_a$ be a linear
combination of paths from the target of $a$ to its source,
homogeneous of weight $-c-w(a)$. Assume $\sum_a(af_a-f_a a)=0$
in $kQ$.

Let $\rho$ be a representation on finite-dimensional graded
$k$-spaces $V_i$ at the vertices, with $V=\bigoplus_i V_i\ne0$,
$\rho(a)$ of weight $w(a)$ and $\rho(f_a)=0$ for every arrow.
Let $\delta$ be the infinitesimal change of basis at $\rho$
and $J$ the linearization there of the equations $\rho(f_a)=0$.
Assume that $\rho$ has only scalar endomorphisms and is rigid,
in the sense that, allowing variations of all weights,
\begin{equation}\label{eq:transverse}
                \ker\delta=k\,\id_V,\qquad\ker J=\im\delta .
\end{equation}
Choose $N\ge3$ so that every path occurring in any $f_a$ has
length at most $N-2$. There is a small stable left
$\Perf(B\GG_m)$-module category $\M$ with graded morphism
objects $H(X,Y)\in\Perf(B\GG_m)$. Here $\xi\in\Perf(B\GG_m)$ is
the weight-one line in cohomological degree zero and
$H(X,Y)_j=\Hom_\M(\xi^j\otimes X,Y)$.

The category $\M$ is generated over $\Perf(B\GG_m)$ by four
objects $P_{i,s}$ at each vertex $i$, with $s=0,1,N-1,N$.
Each has graded endomorphisms $k$ via the unit. In decreasing
order of $s$, with ties ordered arbitrarily, graded morphisms
from a later object to an earlier one vanish.
There is an object $U\in\M$ with
\[
        H(P_{i,s},U)\simeq V_i,\qquad
        H(U,U)\simeq k\oplus\xi^c[-3].
\]
The first inclusion is the unit. Composition followed by
projection to the second summand gives a perfect pairing
\[
        H(X,U)\otimes H(U,X)\longrightarrow\xi^c[-3]
                   \qquad (X\in\M).
\]
\end{mainthm}

The two assertions about $U$ require different arguments. The
self-extensions record the linearization of the chosen relations.
The pairing with a generator will be computed on the associated
graded algebra, where these relations have disappeared.

We use the notation of Section~\ref{sec:background}. The family
$f=(f_a)$ is a hyperpotential, and we call $-c$ its weight.
A variation at $a$ carrying weight $j$ to weight $l$ has weight
$l-j-w(a)$. With these weights $\delta$ has weight zero.

\subsection*{The filtration and its associated graded}
Work in filtered objects of $\QCoh(B\GG_m)$. Concretely we use
$\ZZ$-graded $k[t]$-modules with an additional weight grading,
with $t$ of filtration degree one, weight zero and cohomological
degree zero. Tensor products of filtered objects are over $k[t]$.
We denote the term in filtration degree $j$ by $F_j$. For a
weight-graded object $V$, let $I_s V$ be the free $k[t]$-module
on $V$ in filtration degree $s$. Thus $F_j I_s V$ is zero for
$j<s$ and $V$ for $j\ge s$. We use the same symbol $I_s$ for
the free construction on a bimodule.

The associated graded functor is extension of scalars at $t=0$,
\[
 \operatorname{gr}Y=k\otimes_{k[t]}Y,\qquad
 (\operatorname{gr}Y)_j\simeq\cofib(F_{j-1}Y\xrightarrow{\ t\ }F_jY).
\]
It is symmetric monoidal and preserves
colimits. Objects with no terms in negative filtration degrees
are closed under colimits, extensions and tensor products. For
such an object each $F_j$ is obtained by finitely many extensions
from the associated graded terms up to $j$.

\subsection*{Encoding the commutator identity by a bimodule}
Let $S=\bigoplus_i ke_i$ as in Section~\ref{sec:background}.
We also write $S$ for $I_0 S$ in filtered objects. For the integer $N$ of
Theorem~\ref{th:quiver}, use the following three filtered $S$-bimodules.
\[
\begin{array}{c|c|c|c}
  &\text{basis and direction}&\text{weight}&\text{filtration degree}\\ \hline
 W&a\colon s(a)\to t(a)&w(a)&1\\
 D&a^*\colon t(a)\to s(a)&-c-w(a)&N-1\\
 L&l_i\colon i\to i&-c&N
\end{array}
\]
The table specifies free filtered objects. All three are in
cohomological degree zero. A basis vector from $i$ to $j$ has
left idempotent $e_j$ and right idempotent $e_i$.

Form $B=T_S(W)$. The term $F_j B$ is the space of paths of
length at most $j$. In $B$-bimodules form the cofiber sequence
\begin{equation}\label{eq:theta}
 B\otimes_S L\otimes_S B\xrightarrow{\ \alpha\ }
 B\otimes_S D\otimes_S B\longrightarrow\Theta,
 \qquad
 \alpha(l_i)=e_i\sum_a(aa^*-a^*a)e_i .
\end{equation}
Here $aa^*$ means $a\otimes a^*\otimes1$, and $a^*a$ means
$1\otimes a^*\otimes a$. The map $a^*\mapsto f_a$ from the middle
term to $B$ kills $\alpha$ by \eqref{eq:hyper}. It therefore induces
a map $\varphi\colon\Theta\to B$. The nullhomotopy used here is
unique up to a contractible space of choices, since a bimodule map
from the first term to $B$ is specified by elements of $F_N B$ of
the indicated weights, a discrete space.

\begin{definition}[The filtered algebra]\label{def:algebra}
Apply \eqref{eq:kill} to $\varphi\colon\Theta\to B$. The pushout
\[
 B\xleftarrow{\ \widetilde\varphi\ }T_B(\Theta)\xrightarrow{\ \epsilon\ }B,
 \qquad A:=B\amalg_{T_B(\Theta)}B
\]
defines the filtered algebra $A=B/\!/\varphi$. Write $Z=\operatorname{gr} A$.
\end{definition}

This is the filtered form of the construction associated with a
quiver and hyperpotential \cite{Gi,Ky,La}. We will use only the
displayed universal property.

\begin{lemma}\label{lem:grfree}
The filtration of $A$ is zero in negative degrees, $F_0 A=S$, and every $F_j A$ is a perfect
weight-graded $k$-module. Moreover
\[
             Z\simeq T_{\operatorname{gr}B}
                        \big((\operatorname{gr}\Theta)[1]\big).
\]
\end{lemma}
\begin{proof}
All inputs are in nonnegative filtration degrees. The map
$\varphi$ factors through the filtration shift $tB$, meaning the
free shift with $(tB)_j=F_{j-1}B$ and map to $B$ given by $t$.
Indeed $f_a$ lies in $F_{N-2}B$ and the same commutator identity
holds in $F_{N-1}B$. Thus $\operatorname{gr}\varphi$ is zero.
Associated grading preserves the pushout and the free algebras, so
Lemma~\ref{lem:killmaps} gives the formula.

Each filtration degree of $\operatorname{gr}B$ is finite, and
$\operatorname{gr}\Theta$ is built from the two induced bimodules
in \eqref{eq:theta}, starting in degree $N-1$. Thus only finitely
many tensor powers occur in each degree of $Z$. Each has perfect
terms there, by expanding the cofibers into induced bimodules.
Degree zero consists of the vertex idempotents. The filtration
assertions follow.
\end{proof}

\subsection*{The four layers and the representation}
Put $P_{i,s}=(A e_i)\otimes_{k[t]}I_s k$. For every filtered
left $A$-module $Y$ one has
\begin{equation}\label{eq:layer}
                    H_A(P_{i,s},Y)=e_i F_sY .
\end{equation}
Inside filtered left $A$-modules define
\[
 \M:=\thick\bigl(\xi^j\otimes P_{i,s}\mid
        j\in\ZZ,\ i\in Q_0,\ s\in\{0,1,N-1,N\}\bigr).
\]
This is a $\Perf(B\GG_m)$-submodule. Its generators $P_{i,s}$ satisfy
Lemma~\ref{lem:generators} in decreasing order of $s$, since
\[
            H_A(P_{i,s},P_{j,l})=e_i(F_{s-l}A)e_j .
\]
In particular $H_A$ takes values in $\Perf(B\GG_m)$ on $\M$, by
Lemma~\ref{lem:grfree} and thick closure. We write $H$ for this
restriction.

The representation gives $I_0 V$ a $B$-action by evaluation of
arrows. For any filtered $B$-module $Y$ put
\[
   C_T(Y)=H_S(T\otimes_S I_0 V,Y),\qquad T=W,D,L .
\]
For each basis vector $b\colon i\to l$ of $T$ of weight $w$
and filtration degree $h$, the corresponding summand of $C_T(Y)$
is $V_i^\vee\{-w\}\otimes_k e_l F_hY$.

\begin{lemma}\label{lem:belongs}
The action on $I_0 V$ extends to an $A$-action. The resulting
module $U$ belongs to $\M$ and satisfies $H(P_{i,s},U)=V_i$.
\end{lemma}
\begin{proof}
By \eqref{eq:theta} we have
\begin{equation}\label{eq:relationfiber}
 H_B(\Theta\otimes_B I_0 V,Y)
             \simeq\fib\big(C_D(Y)\xrightarrow{\ \alpha^*\ } C_L(Y)\big).
\end{equation}
For $Y=I_0 V$ both terms on the right lie in cohomological degree
zero. The action of $\varphi$ on $I_0 V$ is zero in $C_D(I_0 V)$
because the relations hold at $\rho$. It therefore admits a
nullhomotopy in the fiber, and the space of such nullhomotopies
is contractible. Use Lemma~\ref{lem:killmaps} to define $U$.

For variable $Y$, formulas \eqref{eq:freehom}, \eqref{eq:killhom}
and \eqref{eq:relationfiber} build $H_A(U,Y)$ by finite fibers and
shifts from
\[
 H_S(I_0 V,Y),\qquad C_W(Y),\qquad C_D(Y),\qquad C_L(Y).
\]
Taking weight zero, these are represented by finite sums of
weight shifts of the four layers in \eqref{eq:layer}. Yoneda
therefore puts $U$ in their thick closure. The last assertion is
\eqref{eq:layer}.
\end{proof}
\subsection*{The two obstructions and the trace line}
We compute $H(U,U)$ by the two fiber sequences of
Section~\ref{sec:actions}. Write $\mathfrak g=\bigoplus_i\End_k(V_i)$
and $E=\bigoplus_a\Hom_k(V_{s(a)},V_{t(a)})$ with the weights on
variations specified above.

\begin{lemma}\label{lem:self}
There is a fiber sequence
\begin{equation}\label{eq:self}
 H(U,U)\longrightarrow \fib(\delta\colon\mathfrak g\to E)
       \xrightarrow{\ \omega\ }
       \fib\big(\delta^\vee\colon E^\vee\{c\}
                       \to\mathfrak g^\vee\{c\}\big)[-1].
\end{equation}
Up to the common choice of orientation of the last map,
$H^1\omega$ is the map induced by $J$ from $\coker\delta$ to
$\ker\delta^\vee\{c\}$.
\end{lemma}
\begin{proof}
For the free action of $W$, \eqref{eq:freehom} gives the middle
term with $\delta(h)_a=h_{t(a)}\rho(a)-\rho(a)h_{s(a)}$.
The target of \eqref{eq:killhom} is computed by
\eqref{eq:relationfiber}. Its two spaces are the indicated duals
by the trace pairing. On matrices $b_a\colon V_{t(a)}\to V_{s(a)}$
the map induced by $\alpha$ has component
\[
           \sum_{t(a)=i}\rho(a)b_a-\sum_{s(a)=i}b_a\rho(a) .
\]
This is the transpose of $\delta$.

To compute $H^1\omega$, compose the target with projection to
$E^\vee\{c\}[-1]$. This is injective on $H^1$.
By Remark~\ref{rem:restriction} the resulting map is the obstruction
to compatibility with the nullhomotopies of the $f_a$ alone.
On the fiber $E[-1]$ of the map to $\mathfrak g$ it is restriction
along $a^*\mapsto f_a$. Lemmas~\ref{lem:obstructionword} and~\ref{lem:word} compute it
by inserting
the variation into each letter of $f_a$ in turn. This is exactly
$J$, with the same orientation for all $a$. It descends by
Lemma~\ref{lem:linear}.
\end{proof}

\begin{corollary}\label{cor:top}
Under \eqref{eq:transverse} the unit and a trace identify
$H(U,U)\simeq k\oplus\xi^c[-3]$. The composite of the boundary
maps in \eqref{eq:relationfiber} and \eqref{eq:self} gives
\begin{equation}\label{eq:looptrace}
         \mathfrak g^\vee\{c\}[-3]\longrightarrow H(U,U)
                        \xrightarrow{\ \Tr\ }\xi^c[-3]
\end{equation}
equal to the sum of matrix traces.
\end{corollary}
\begin{proof}
The map from $\coker\delta$ to $\ker\delta^\vee\{c\}$ is injective
by rigidity, and the dimensions are equal. Thus degree zero of
$H(U,U)$ is $\ker\delta$, the scalar line, and its only other
cohomology is $\coker(\delta^\vee)\{c\}$ in degree three.
The latter is the dual of the scalar line with weight increased
by $c$. Evaluating on $\id_V$ is the sum of matrix traces.
Use this identification on the quotient given by the two boundary
maps to fix the trace. The splitting follows since weight-graded
vector spaces over a field are semisimple.
\end{proof}
\section{The trace pairing from multiplication in the associated graded}\label{sec:end}

We complete the proof of Theorem~\ref{th:quiver}. Recall the
filtered algebra $A$ of Definition~\ref{def:algebra}, its module
$U$ on $I_0 V$ and the objects $P_{i,s}$ of \eqref{eq:layer}.
The trace is fixed by \eqref{eq:looptrace}. We first verify the
pairing for $s=N$. To pass to smaller $s$ we show that the
cofiber of $P_{i,s+1}\to P_{i,s}$ receives no maps from $U$.
The argument uses one relation in the associated graded algebra.

\subsection*{Evaluation in the last layer}
\begin{lemma}\label{lem:toplayer}
The trace pairing \eqref{eq:relative} for $X=P_{i,N}$ is the
evaluation pairing between $V_i$ and $V_i^\vee\{c\}[-3]$.
\end{lemma}
\begin{proof}
For $Y=P_{i,N}$ the terms $F_0 Y,F_1 Y,F_{N-1}Y$ vanish and
$F_N Y=Se_i$. Thus both terms in \eqref{eq:freehom} computing
$H_B(U,Y)$ vanish. In \eqref{eq:relationfiber} only $C_L(Y)$
remains. The two boundary maps therefore identify
\[
                 C_L(Y)[-3]\simeq H(U,Y),\qquad
                 C_L(Y)=V_i^\vee\{c\}.
\]
By naturality of these boundaries, postcomposition with
$v\in H(Y,U)=V_i$ sends a functional $\lambda$ to the
endomorphism $v\otimes\lambda$ at vertex $i$. By
\eqref{eq:looptrace} its trace is $\Tr(v\otimes\lambda)=\lambda(v)$.
\end{proof}

\subsection*{A quadratic relation in filtration degree \texorpdfstring{$N$}{N}}
Write $Z=\operatorname{gr} A$. In this section $W,D,L$ also denote
the associated graded bimodules of the table in
Section~\ref{sec:tan}. They are concentrated in filtration degrees
$1,N-1,N$, respectively. Put $R=W\oplus D[1]$, with the second
summand now in cohomological degree $-1$. We use subscripts for
filtration degrees of graded objects.

\begin{definition}[The quadratic relation]
Define $\eta\colon L[1]\to R\otimes_S R$ by
\begin{equation}\label{eq:quadratic}
               l_i[1]\longmapsto
       e_i\sum_a\big(a\otimes a^*[1]-a^*[1]\otimes a\big)e_i .
\end{equation}
Here $a^*[1]$ denotes the basis element of the shifted line.
\end{definition}

\begin{lemma}\label{lem:gr}
The associated graded algebra is the pushout
\[
 T_S(R)\xleftarrow{\ \widetilde\eta\ }T_S(L[1])
 \xrightarrow{\ \epsilon\ } S,\qquad
 Z\simeq T_S(R)\amalg_{T_S(L[1])} S,
\]
where $\widetilde\eta$ extends \eqref{eq:quadratic} and
$\epsilon$ is the augmentation. For $0<n<N$ multiplication
$(R\otimes_S Z)_n\to Z_n$ is an equivalence. In degree $N$
there is a cofiber sequence
\begin{equation}\label{eq:leading}
             L[1]\xrightarrow{\ \eta\ }(R\otimes_S Z)_N
                          \xrightarrow{\ \mathrm{mult}\ } Z_N .
\end{equation}
The first arrow is injective on cohomology.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:grfree} a map out of $Z$ is a map out of
$T_S(W)$ together with a bimodule map out of
$(\operatorname{gr}\Theta)[1]$. By \eqref{eq:theta} the latter
is a choice of images for $D[1]$ and a nullhomotopy of the composite
with \eqref{eq:quadratic}. The sign between the terms is the one
in $\alpha$. The arrows in $W$ have cohomological degree zero,
so suspending the formula adds no interchange sign.
This proves the pushout description.

In filtration degrees at most $N$ the free algebra of
Lemma~\ref{lem:grfree} has only its zeroth and first tensor powers
over $T_S(W)$, since $2(N-1)>N$. The zeroth consists of words in
$W$. The first is the cofiber given by \eqref{eq:theta} after
suspension. Its middle term consists of words with one letter from
$D[1]$ and its first term contributes only $L[1]$ in degree $N$.
Thus below $N$ the words are free, and in degree $N$ they are
subject to the single cofiber in \eqref{eq:leading}. Decomposing a
nonempty word by its first letter on the left gives the multiplication
maps stated above. The images of the $l_i[1]$ are nonempty sums of
distinct words with coefficients $\pm1$, in disjoint vertex
components since there are no isolated vertices. This gives injectivity.
\end{proof}

\subsection*{Why the smaller layers give the same pairing}
Write $V$ for $\operatorname{gr}U$, supported in filtration degree
zero with the augmentation action. For $0\le s<N$ let $Y$ be $Ze_i$
with generator in filtration degree $s$. We will show that
$H_Z(V,Y)=0$.

Put
\[
  C_0=H_S(V,Y),\qquad C_1=H_S(R\otimes_S V,Y),\qquad
  C_2=H_S(L[1]\otimes_S V,Y).
\]
As in Section~\ref{sec:actions}, the morphism objects retain
all weights and preserve filtration degree. Thus $C_0$ uses $Y_0$
and $C_2$ uses $Y_N$. By Lemmas~\ref{lem:freemaps},
\ref{lem:killmaps} and~\ref{lem:gr} we have
\begin{equation}\label{eq:doublefiber}
       H_Z(V,Y)\longrightarrow\fib(C_0\longrightarrow C_1)
                          \xrightarrow{\ \omega\ }C_2[-1].
\end{equation}

\begin{lemma}\label{lem:contract}
Under the equivalence
\begin{equation}\label{eq:contract}
 C_1\xrightarrow{\ \sim\ }H_S(L[1]\otimes_S V,R\otimes_S Y),
 \qquad b\longmapsto(1\otimes b)(\eta\otimes1),
\end{equation}
the map $C_1\to C_2$ induced by $\omega$ is the action of $R$
on $Y$ up to sign. It gives a short exact sequence
\[
       0\longrightarrow H^*C_0\longrightarrow H^*C_1
        \longrightarrow H^*C_2\longrightarrow 0 .
\]
\end{lemma}
\begin{proof}
The components of $\eta$ identify each arrow with the dual of
its opposite, with the indicated shift and weight. In particular
contraction \eqref{eq:contract} pairs the two direct summands of
$R$ in opposite order, by an equivalence on each.
For the map induced by $\omega$, apply Lemmas~\ref{lem:obstructionword}
and~\ref{lem:word} to
the words of length two in $\eta$. Inserting $b$ in the left
letter gives zero since the right letter acts on $V$ by zero.
Inserting it in the right letter gives exactly \eqref{eq:contract}
followed by the left action.

Set $n=N-s$. Under \eqref{eq:contract} this action is induced
by $(R\otimes_S Z)_n e_i\to Z_n e_i$. If $s>0$ this is an
equivalence by Lemma~\ref{lem:gr}, and $C_0=0$.
If $s=0$, apply $H_S(L[1]\otimes_S V,-)$ in filtration degree
$N$ to \eqref{eq:leading} at $e_i$. The first term identifies
with $H_S(V,Se_i)=C_0$, since $L$ is a shift of the unit
bimodule. The first map sends $t$ to $\eta$ applied to $t$.
Indeed $C_0\to C_1$ sends $t$ to the negative of the action
on $1\otimes t$ by \eqref{eq:freehom}, so contraction gives this
map up to sign. The injectivity in Lemma~\ref{lem:gr} now gives
the short exact sequence.
\end{proof}

\begin{lemma}\label{lem:layers}
For $0\le s<N$ multiplication by $t$ on the filtration induces an equivalence
\[
 H_A(U,P_{i,s+1})\xrightarrow{\ \sim\ } H_A(U,P_{i,s}).
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:contract}, the cohomology of
$\fib(C_0\to C_1)$ is the cokernel of $H^*C_0\to H^*C_1$ shifted
by $[-1]$, and $\omega$ identifies it with the cohomology of
$C_2[-1]$. Thus \eqref{eq:doublefiber} gives $H_Z(V,Y)=0$.

The cofiber of $P_{i,s+1}\to P_{i,s}$ is $Y$, restricted along
$A\to Z$ by the description of associated grading. By extension
of scalars $H_A(U,Y)=H_Z(\operatorname{gr} U,Y)=0$. This gives
the asserted equivalences.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:quiver}]
The category and the module were constructed in
Section~\ref{sec:tan}. Lemma~\ref{lem:belongs} gives their values
on the generators and Corollary~\ref{cor:top} gives the trace.
Each map $P_{i,N}\to P_{i,s}$ acts as the identity of $V_i$ on
mapping into $U$, by \eqref{eq:layer}. It gives an equivalence
on mapping out of $U$ by Lemma~\ref{lem:layers}. Thus the pairing
of Lemma~\ref{lem:toplayer} transports to every generator. It
remains perfect after tensoring the generator by any object of
$\Perf(B\GG_m)$ by rigidity, and it extends to all of $\M$ by thick closure.
\end{proof}
\section{From the relative trace to two Euler pairings}\label{sec:apply}

It remains to pass from the graded object of Theorem~\ref{th:quiver}
to the two spherical objects of Proposition~\ref{prop:input} and
compute their Euler images. We first do this by changing degrees
on both sides. We then explain why larger orders require a
different construction on one side.

Throughout this section we assume the hypotheses of
Theorem~\ref{th:quiver}. Write $\M$ for its $\Perf(B\GG_m)$-module
category and $U$ for the object with trace line $\xi^c[-3]$. The
space at vertex $i$ has weight decomposition $V_i=\bigoplus_j V_{i,j}$.

\subsection*{Sending the weight-one line to a shift}
We first apply the change of scalars of Definition~\ref{def:change}
and compute the Euler image in the resulting category.

\begin{proposition}\label{prop:ordinary}
Let $\M,U$ be as in Theorem~\ref{th:quiver} and let $r\in\ZZ$
with $3-rc\ne0$. Give $\Perf(k)_r$ the right action
$W\cdot\xi^j=W[rj]$. Then
$\M_r=\Perf(k)_r\otimes_{\Perf(B\GG_m)}\M$ is smooth proper
with a full exceptional collection of length $4|Q_0|$. The
image $U_r$ of $U$ is $(3-rc)$-spherical with Euler image
generated by the signed dimensions of the vertex spaces
\begin{equation}\label{eq:vertex}
              \sum_j(-1)^{rj}\dim_k V_{i,j},\qquad i\in Q_0 .
\end{equation}
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:generators} and Theorem~\ref{th:change} with $q=3$.
The classes of the exceptional objects generate $K_0$ by
Lemma~\ref{lem:additive}. For each layer $s$ at vertex $i$,
Lemma~\ref{lem:adj} gives
\[
        \Hom_{\M_r}\big((P_{i,s})_r,U_r\big)
                  \simeq\bigoplus_j V_{i,j}[rj] .
\]
Taking Euler characteristics gives \eqref{eq:vertex}.
Reversing the two arguments introduces the same sign at every
vertex by \eqref{eq:pair}, so the subgroup is unchanged.
\end{proof}

\subsection*{Why two changes of degree give a boundary of order at most two}
For a weight-graded space $M$ write $P_M(t)=\sum_j\dim_k(M_j)t^j$.
These are Laurent polynomials over the integers, in every
characteristic. In particular \eqref{eq:vertex} is $P_{V_i}((-1)^r)$.

\begin{proposition}\label{prop:divisor}
If $rc$ is even, every common positive divisor of
\eqref{eq:vertex} divides $rc/2$. If both spherical objects of
Theorem~\ref{th:glue} arise from Proposition~\ref{prop:ordinary},
possibly from different quivers, then the order of the boundary
divides two.
\end{proposition}
\begin{proof}
Put $T=E/\im\delta$ as in Section~\ref{sec:background}. The form
of Corollary~\ref{cor:slice} pairs weight $j$ perfectly with weight
$c-j$. Indeed inserting a variation of weight $j$ in $f_a$ gives
a map of weight $j-c-w(a)$, which the matrix trace pairs with a map
of opposite weight. Thus $P_T(t)=t^cP_T(t^{-1})$.

Set $Q_M(t)=P_M(t^r)$. Differentiating
$Q_T(t)=t^{rc}Q_T(t^{-1})$ at $-1$ gives
\[
                    -Q_T'(-1)=(rc/2)Q_T(-1).
\]
Let $m$ divide all $Q_{V_i}(-1)$. The terms of $Q_E$ and
$Q_{\mathfrak g}$ are products $t^b Q_{V_i}(t^{-1})Q_{V_l}(t)$.
Hence each value and first derivative at $-1$ vanish modulo $m$.
Since $Q_T=Q_E-Q_{\mathfrak g}+1$ by the scalar kernel condition,
$Q_T(-1)\equiv1$ and $Q_T'(-1)\equiv0$ modulo $m$.
This proves the divisibility. For the two dimensions $1-e,1+e$
the values of $rc/2$ are $1+e/2,1-e/2$. A common divisor divides
their sum.
\end{proof}

The same argument at $1$ bounds the possible trace weights.
If $m$ divides every $\dim V_i$, then $2P_T'(1)=cP_T(1)$,
$m\mid P_T'(1)$ and $P_T(1)\equiv1\bmod m^2$. Hence $m\mid c$,
and $2m\mid c$ when $m$ is even. We will use $c=2m$.

\subsection*{Using a cyclic grading for the positive dimension}
To obtain larger orders we keep the change $r=2$ for one category.
For the other we use the projection of Section~\ref{sec:cycle}.

\begin{proposition}\label{prop:both}
Under the hypotheses of Theorem~\ref{th:quiver} suppose $c\ge3$.
Put $\ell=c-1$ and $m=\gcd_i\dim_k V_i$.
There are smooth proper categories $\D_-,\D_+$ with spherical
objects of dimensions $1-2\ell,1+2\ell$, respectively. Both Euler
images are $m\ZZ$. The category $\D_-$ has a full exceptional
collection of length $4|Q_0|$. The category $\D_+$ is the right
orthogonal to an exceptional collection of length $\ell-1$ in a
smooth proper category with a full exceptional collection of
length $4\ell|Q_0|$.
\end{proposition}
\begin{proof}
Take $\D_-=\M_2$ and $U_-=U_2$. In Proposition~\ref{prop:ordinary} the dimension
is $3-2c=1-2\ell$ and every term in \eqref{eq:vertex} has positive
sign. This gives the first object.

Apply Proposition~\ref{prop:colors} to
$\E=\Perf(B\mu_\ell)\otimes_{\Perf(B\GG_m)}\M$. It gives the exceptional cycle
$G_0,\ldots,G_{\ell-1}$ and the full exceptional collection of the
stated length. Set
\[
 \D_+=\langle G_1,\ldots,G_{\ell-1}\rangle^\perp\subset\E,
 \qquad U_+=LG_0,
\]
where $L\colon\E\to\D_+$ is left adjoint to the inclusion by
Lemma~\ref{lem:projection}. By Proposition~\ref{prop:project},
$U_+$ is $(1+2\ell)$-spherical. The projections $LP$ of the
exceptional generators of $\E$ generate $K_0(\D_+)$ since $L$
has a section. For $P$ lying over vertex $i$, equations
\eqref{eq:cyceuler} and \eqref{eq:colorchi} give
$\chi_{\D_+}(U_+,LP)=-\dim V_i$. This proves the claim.
\end{proof}
\section{Prescribing the linearization of a relation}\label{sec:relations}

We will choose the matrices of a representation first and prescribe
the derivatives of the relations afterwards. The key observation
is that a choice of paths representing matrix units provides both
a complement to the infinitesimal changes of basis and relations
whose derivatives read off coordinates on that complement.

\subsection*{A projection defined by matrix units}
Work over a field or over $\ZZ$, writing $R$ for the coefficient
ring. Let $\rho\colon RQ\to\End_R(V)$ be a surjective weight-preserving
representation. Give each vertex module a finite homogeneous basis.
As in Section~\ref{sec:background}, let $E$ be the module of arrow
variations and let $\delta$ be the infinitesimal change of basis.
Put $T=E/\im\delta$. For a path polynomial $f$, let $D f(B)$ denote
the coefficient of $t$ in $(\rho+tB)(f)$ modulo $t^2$.
If $\rho(f)=0$, this derivative vanishes on changes of basis and
so descends to $T$.

Index the basis of $V$ by $v_i$, with weights $w_i$, and fix one
vector $v_0$. Choose homogeneous path polynomials $\widetilde E_{ij}$ with
values the matrix units $E_{ij}$. These can be taken with the
indicated endpoints and weight $w_i-w_j$ by projecting to the
corresponding summand. Set $P_i=\widetilde E_{i0}$. For $B\in E$ define a
vertex-preserving endomorphism $A(B)$ by its columns
\[
                       A(B)v_i=D P_i(B)v_0 .
\]

\begin{lemma}\label{lem:projectionmatrix}
The map $\pi(B)=B-\delta A(B)$ identifies $T$ with a graded
direct summand of $E$. For an arrow $a$ and $v_i$ at its source,
the relation
\begin{equation}\label{eq:colrel}
              R_{ai}=aP_i-\sum_j\rho(a)_{ji}P_j
\end{equation}
vanishes at $\rho$ and satisfies $D R_{ai}(B)v_0=\pi(B)_a v_i$.
\end{lemma}
\begin{proof}
For a change of basis $\delta H$ the derivative of $P_i$ is
$[H,E_{i0}]$. Evaluating on $v_0$ gives
$A(\delta H)=H-H_{00}\id_V$. Thus $\pi$ kills $\im\delta$ and
induces the identity on $T$. It preserves weights by construction.

At $\rho$ the two terms of \eqref{eq:colrel} have the same
column at $v_0$ and all other columns zero. Differentiating that
column gives
\[
      B_a v_i+\rho(a)A(B)v_i-A(B)\rho(a)v_i
                             =\pi(B)_a v_i .\qedhere
\]
\end{proof}

\subsection*{Realizing a matrix of linear forms}
For vertices $u,v$ write $M_{uv}(b)$ for the module of variations
of an arrow $u\to v$ of weight $b$. The weight of an entry is the
weight of its output minus that of its input minus $b$.

\begin{proposition}\label{prop:prescribe}
Every weight-preserving linear map $T\to M_{uv}(b)$ is $D f$
for a path polynomial $f\in e_v RQ e_u$ of weight $b$
satisfying $\rho(f)=0$. Over $\ZZ$ the module $T$ is free, and
the construction commutes with passage to any field.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:projectionmatrix} any entry of the desired
map is a linear combination of entries of $\pi(B)$ of the same
weight. To place the $(j,i)$ entry of $\pi(B)_a$ in position
$(l,h)$, take
\[
                        \widetilde E_{lj}R_{ai}\widetilde E_{0h}.
\]
Its derivative is $(\pi(B)_a)_{ji} E_{lh}$ since $R_{ai}$ vanishes
at $\rho$. The equality $w_j-w_i-w(a)=w_l-w_h-b$ gives the
required weight $b$. Sum these polynomials. Finally $\pi$ splits
the quotient over $\ZZ$, so $T$ is free and the same formulas
apply after extension of scalars.
\end{proof}

\subsection*{Adding arrows to impose the chosen equations}
We return to a field $k$. We now turn the prescribed relations into a hyperpotential.
For a list $f_s$ of weight $b_s$ with endpoints $i_s\to j_s$
and $\rho(f_s)=0$, put
\[
   M=\bigoplus_s M_{i_s j_s}(b_s),\qquad D=(D f_s)_s\colon T\to M.
\]
Adjoin an arrow $h_s\colon j_s\to i_s$ of weight $-c-b_s$ for each
relation. Extend $\rho$ by zero on them. Set $W_0=\sum_s h_s f_s$.

\begin{lemma}\label{lem:multipliers}
Suppose $D$ is surjective. Let $g^0$ be a hyperpotential of weight
$-c$ on the original quiver vanishing at $\rho$. On the enlarged
quiver take the hyperpotential
\[
 g_{h_s}=\partial_{h_s}W_0=f_s,\qquad
 g_a=\partial_aW_0+g^0_a\quad(a\text{ an original arrow}).
\]
Let $B_0$ be the form on $T$ obtained by linearizing $g^0$
as in Corollary~\ref{cor:slice}.
If its restriction to $\ker D$ is nonsingular, then the extended
representation is a rigid solution with scalar endomorphisms.
\end{lemma}
\begin{proof}
The equations at the new arrows are $f_s=0$. At an old arrow
every term coming from $W_0$ contains a new arrow. Thus the extended
representation satisfies the equations and its endomorphisms are
unchanged. Infinitesimal changes of basis have zero component at
the new arrows. Using the trace pairing on matrices, the quotient
of all variations by changes of basis is $T\oplus M^\vee$ as a
vector space. On this space the form of Corollary~\ref{cor:slice} is
\[
     ((u,\eta),(v,\xi))\longmapsto
                    B_0(u,v)+\eta(Dv)+\xi(Du).
\]
For a vector in its left kernel, varying $\xi$ gives $Du=0$.
Taking $v\in\ker D$ next gives $u=0$. Surjectivity of $D$ then
gives $\eta=0$. This proves rigidity.
\end{proof}
\section{Six arrows and a boundary of order two}\label{sec:short}

We prove Proposition~\ref{prop:input}(i) and construct the
two-periodic example of Theorem~\ref{th:main}. We give all the
matrices and relations here. The verification uses the slice
criterion of Corollary~\ref{cor:slice}. Seven entries can be fixed
by changes of basis, and the remaining seventeen directions are
accounted for by two matrix equations and one scalar coordinate.

\subsection*{Two matrix equations on a pair of two-dimensional spaces}
Let $k$ be any field. There are two vertices
$1,2$ with idempotents $e_1,e_2$. Recall that paths are multiplied
from right to left.

\begin{definition}[Six arrows and their relations]
The arrows of $Q$ and their weights are
\[
 \begin{array}{c|rrrrrr}
  \text{arrow} &x&y&p&q&h&r\\\hline
  \text{direction}&1\to1&2\to2&1\to2&2\to1&2\to2&1\to2\\
  \text{weight}&0&-1&1&0&-4&-4
 \end{array}
\]
Put
\begin{equation}\label{eq:potential}
 \begin{aligned}
 F&=ypq+pxqy-e_2,&\qquad G&=x^2q+qpqy,\\
 W_0&=hF+rG .
 \end{aligned}
\end{equation}
Take the hyperpotential
\begin{equation}\label{eq:sixrel}
 f_a=\partial_a W_0\quad(a\ne y),\qquad
 f_y=\partial_y W_0+y^3 .
\end{equation}
Indeed $[y,y^3]=0$. Both $F$ and $G$ have weight zero, so $W_0$
and the hyperpotential have weight $-4$.
\end{definition}

As in Example~\ref{ex:mult}, the multipliers $h,r$ impose $F=G=0$.
The term $y^3$ will account
for the last coordinate. When $2$ is invertible, \eqref{eq:sixrel}
consists of the cyclic derivatives of $W_0+y^4/4$.

\begin{definition}[The representation]
Take $V_1=V_2=k^2$ with basis weights $(0,0)$ and $(0,1)$,
respectively. Define $\rho$ by the following values, denoting an
arrow and its value by the same letter.
\begin{equation}\label{eq:point}
 x=\begin{pmatrix}0&0\\1&0\end{pmatrix},\quad
 y=\begin{pmatrix}0&1\\0&0\end{pmatrix},\quad
 p=\begin{pmatrix}0&0\\1&1\end{pmatrix},\quad
 q=\begin{pmatrix}1&0\\0&0\end{pmatrix},\quad h=r=0.
\end{equation}
\end{definition}

\begin{lemma}\label{lem:critical}
The representation $\rho$ respects weights and satisfies the
relations \eqref{eq:sixrel}.
\end{lemma}
\begin{proof}
The nonzero entries have the prescribed weights. The matrices $ypq$
and $pxqy$ are the two complementary diagonal projectors, and
$x^2=qp=y^2=0$. Thus $F=G=0$. The other cyclic derivatives
of $W_0$ vanish since each term contains $h$ or $r$. Also $y^3=0$.
\end{proof}

\subsection*{Fixing seven entries by changes of basis}
The six arrow matrices have $24$ entries. Changes of basis at
the two vertices supply $8$ parameters, of which simultaneous scalars
act trivially. We will account for the other seven by fixing seven
matrix entries. Recall the infinitesimal action at \eqref{eq:point}
\[
 \delta(A)_a=A_{t(a)}\rho(a)-\rho(a)A_{s(a)},\qquad
 A=(A_1,A_2)\in\End(V_1)\oplus\End(V_2).
\]
Fix seven entries by taking the affine subspace through $\rho$
given by
\begin{equation}\label{eq:slice}
 x=\begin{pmatrix}0&a\\1&b\end{pmatrix},\qquad
 y=\begin{pmatrix}0&1\\z&t\end{pmatrix},\qquad
 p=\begin{pmatrix}u&v\\1+\ell&1+n\end{pmatrix},\qquad
 q=\begin{pmatrix}1&0\\0&s\end{pmatrix},
\end{equation}
with $h,r$ arbitrary.

\begin{lemma}\label{lem:slice}
The kernel of $\delta$ consists of scalars. The tangent space of
\eqref{eq:slice} is complementary to $\im\delta$.
\end{lemma}
\begin{proof}
Suppose $\delta(A)$ is tangent to \eqref{eq:slice}. The fixed first
row of $y$ gives $A_2=\lambda I+\mu y$ at \eqref{eq:point}.
The fixed entries of $q$ give $\mu=0$ and $A_1v=\lambda v$
for the first basis vector $v$ of $V_1$. The fixed first column
of $x$ then gives $A_1xv=\lambda xv$. Thus $A$ is scalar.
The orbit tangent space has dimension $8-1=7$, as required.
\end{proof}

\subsection*{Rigidity in the seventeen remaining directions}
By Corollary~\ref{cor:slice} it remains to test the linearization $J$
of \eqref{eq:sixrel} on the slice \eqref{eq:slice}. Eight coordinates
come from $h,r$. We show that the two equations $F=G=0$ pair these
with eight of the remaining nine directions.

\begin{lemma}\label{lem:hessian}
On the tangent space of \eqref{eq:slice} the form
$(B,B')\mapsto\langle J(B),B'\rangle$ is nonsingular.
\end{lemma}
\begin{proof}
Multiplying the matrices in \eqref{eq:slice} to first order gives
\[
 F_1=\begin{pmatrix}\ell&v+s\\t&n\end{pmatrix},\qquad
 G_1=\begin{pmatrix}a&u\\b&s\end{pmatrix}.
\]
Their eight entries, together with $z$, are coordinates on the
variations of $x,y,p,q$. The quadratic part of $\Tr W_0$ is
$\Tr(hF_1)+\Tr(rG_1)$. Its mixed second derivative pairs these
eight entries with the eight entries of $h,r$ by the trace pairing,
leaving only $z$.

For the additional term $y^3$, write $B_y$ for the variation at $y$.
At \eqref{eq:point} its derivative is
\[
          y^2B_y+yB_y y+B_y y^2=yB_y y=z y .
\]
Pairing with $B'_y$ gives $\Tr(z y B'_y)=zz'$. Thus the form
is the orthogonal sum of eight hyperbolic planes and the line
with entry $1$.
\end{proof}

This last entry explains the use of a hyperpotential. In characteristic
two the Hessian of a polynomial is alternating, so it would be
singular on this $17$-dimensional slice.

\subsection*{Two changes of scalars and the periodic boundary}
\begin{proof}[Proof of Proposition~\ref{prop:input}\textup{(i)}]
By Lemmas~\ref{lem:critical}, \ref{lem:slice} and~\ref{lem:hessian}
and Corollary~\ref{cor:slice}, the representation is a rigid
solution with scalar endomorphisms. Neither vertex is isolated.
The longest paths in the relations have length four, so we may
take $N=6$ in Theorem~\ref{th:quiver}. Its category $\M$ is
generated over $\Perf(B\GG_m)$ by the layers $0,1,5,6$ at
the two vertices. The trace line for $U$ is $\xi^4[-3]$.

Apply Proposition~\ref{prop:ordinary} with the two right module
structures of Definition~\ref{def:change}. The last two columns
give the signed dimensions \eqref{eq:vertex}.
\[
 \begin{array}{c|c|c|cc}
 \text{category}&\text{trace line}&\text{spherical dimension}
           &\text{vertex }1&\text{vertex }2\\ \hline
  \D_-=\Perf(k)_1\otimes_{\Perf(B\GG_m)}\M & k[1]&-1&2&0\\
  \D_+=\Perf(k)_0\otimes_{\Perf(B\GG_m)}\M & k[-3]&3&2&2
 \end{array}
\]
At the second vertex the weights $0,1$ give $1-1=0$ in the first
row. Each row generates $2\ZZ$, and both collections have length
$4\cdot2=8$.
\end{proof}

\begin{corollary}\label{cor:short}
Take $U_-=U_1\in\D_-$ and $U_+=U_0\in\D_+$ in the two rows above.
For the localizations $p_i$ of \eqref{eq:periodmap}, the pullback
\[
 \C_2=\big(\D_-/\thick(U_-)\big)
     \times_{\Perf(k[\beta^{\pm1}])}
    \big(\D_+/\thick(U_+)\big),\qquad |\beta|=2 ,
\]
of \eqref{eq:cm} is smooth and proper. The class
$\partial[k[\beta^{\pm1}]]$ generates $K_{-1}(\C_2)\cong\ZZ/2$.
In particular $\C_2$ admits no admissible embedding in $\Perf(X)$
for $X$ smooth projective over $k$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{th:glue} with $e=2$ and $m_-=m_+=2$, then
use vanishing of $K_{-1}(\Perf(X))$ as in the introduction.
\end{proof}
\section{Six arrows for every cyclic order}\label{sec:example}

We prove Proposition~\ref{prop:input}(ii).
Fix $m\ge2$. We use a new representation, including when $m=2$.
We reuse the letters of Section~\ref{sec:short} for the arrows,
with the direction of $r$ reversed. The first four arrows act on
two spaces of dimension $m$. The calculation of the variations modulo changes of
basis will give two matrix spaces and a line. Two more arrows will
impose the matrix equations by Lemma~\ref{lem:multipliers}.
A single power of one loop will account for the line.

\subsection*{A shift and its partial inverse}
At vertices $1$ and $2$ take respectively the spaces
\[
        V_1=\la b_0,\ldots,b_{m-2},b_*\ra,\qquad
        V_2=\la a_0,\ldots,a_{m-1}\ra .
\]
The numerical subscripts are the weights, and $b_*$ has weight zero.
For $m=2$ the first space has just $b_0,b_*$. The four arrows are
\[
  \begin{array}{c|cccc}
             &x&y&p&q\\\hline
  \text{direction}&1\to1&2\to2&1\to2&2\to1\\
  \text{weight}&0&-1&1&0
  \end{array}
\]

\begin{definition}[The four matrices]\label{def:matrices}
Define the four arrow maps on the indicated bases by
\[
 \begin{array}{lll}
 x b_0=b_*,\quad x b_*=b_0,& x b_i=0 & (1\le i\le m-2),\\
 y a_0=0,&y a_i=a_{i-1} & (1\le i\le m-1),\\
 p b_*=0,& p b_j=a_{j+1}&(0\le j\le m-2),\\
 q a_{m-1}=0,&q a_j=b_j &(0\le j\le m-2).
 \end{array}
\]
Write $\rho$ for this representation and use each arrow letter also
for its value.
\end{definition}

\begin{lemma}\label{lem:onto}
The representation respects weights and the path algebra maps onto
$\End_k(V_1\oplus V_2)$.
\end{lemma}
\begin{proof}
The weights follow from the subscripts. The product $s=pq$ is the
raising shift. Since $e_2-sy$ projects onto $ka_0$, the matrices
$s^i(e_2-sy)y^j$ give every matrix unit on $V_2$.
Composing on the left with $q$ and on the right with $p$ supplies
all output rows $b_j$ and input columns $b_j$ for $0\le j\le m-2$.
Composing further with $x$ supplies the missing row and column at
$b_*$. Thus every matrix unit is in the image.
\end{proof}

\subsection*{Two matrix spaces and one remaining direction}
Write $T$ for the space of variations of these four matrices modulo
infinitesimal changes of basis. Recall from
Section~\ref{sec:relations} that $M_{ij}(b)$ is the space of
variations of an arrow $i\to j$ of weight $b$.

\begin{lemma}\label{lem:identity}
As weight-graded spaces,
\begin{equation}\label{eq:count}
         T\simeq M_{22}(0)\oplus M_{12}(1)\oplus k\{m\},
\end{equation}
where $k\{m\}$ denotes a line of weight $m$.
The last coordinate may be taken to be $z$, the coefficient of
$a_{m-1}$ in the variation of $y$ applied to $a_0$.
\end{lemma}
\begin{proof}
Use the Laurent characters of Proposition~\ref{prop:divisor}.
Write $a=1+t+\cdots+t^{m-1}$ for the character of $V_2$ and
$b=1+\sum_{j=0}^{m-2}t^j$ for that of $V_1$. A star denotes
substitution of $t^{-1}$ for $t$. The scalar kernel of the
infinitesimal action follows from Lemma~\ref{lem:onto}. Subtracting
the changes of basis gives
\begin{align*}
 P_T
 &=\underbrace{bb^*+t aa^*+t^{-1}ab^*+ba^*}_{\text{four arrows}}
               -(bb^*+aa^*)+1\\
 &=aa^*+t^{-1}ab^*+1+\big((t-2)a+b\big)a^*\\
 &=aa^*+t^{-1}ab^*+t^m.
\end{align*}
Indeed $(t-2)a+b=t^{m-1}(t-1)$ and $t^{m-1}a^*=a$.
This proves \eqref{eq:count} by equality of all weight dimensions.

Neither matrix space in \eqref{eq:count} has weight $m$.
The coordinate $z$ has that weight and vanishes on changes of
basis since $ya_0=0$ and $\im y$ misses $a_{m-1}$. Varying $y$
alone shows that $z$ is nonzero on $T$.
\end{proof}

\subsection*{Relations with nonsingular linearization}
We choose both relations over $\ZZ$. The matrix units in the proof
of Lemma~\ref{lem:onto} work over $\ZZ$, so Proposition~\ref{prop:prescribe}
applies. The weight ranks of the free module $T$ are given by
Lemma~\ref{lem:identity} over $\QQ$. Its weight-$m$ summand maps
onto $\ZZ$ by $z$, as seen by varying the single indicated entry
by one. Thus \eqref{eq:count} holds over $\ZZ$ with this last
coordinate, by choosing bases in the other weights.
Proposition~\ref{prop:prescribe} realizes the first two projections
as the derivatives of relations
\[
               F\colon 2\to2,\quad w(F)=0,\qquad
               G\colon 1\to2,\quad w(G)=1 ,
\]
both vanishing at $\rho$. Thus over every field we have an isomorphism
\[
 (D F,D G,z)\colon T\xrightarrow{\ \sim\ }
 M_{22}(0)\oplus M_{12}(1)\oplus k\{m\}.
\]
Adjoin two arrows
\[
        h\colon 2\to2,\quad w(h)=-2m,\qquad
        r\colon 2\to1,\quad w(r)=-2m-1
\]
acting by zero. The weight of $r$ compensates for the weight one of
$G$, so $W_0=hF+rG$ is homogeneous of weight $-2m$. Use the relations
\begin{equation}\label{eq:relations}
     f_a=\partial_aW_0\quad(a\ne y),\qquad
     f_y=\partial_yW_0+y^{2m-1}.
\end{equation}

\begin{lemma}\label{lem:rigid}
The six matrices form a rigid solution of a hyperpotential of weight
$-2m$ with only scalar endomorphisms.
\end{lemma}
\begin{proof}
The added term has the required weight and
$[y,y^{2m-1}]=0$. Since $y^m=0$ at $\rho$, it vanishes there.
For a variation $B_y$ of $y$ its derivative is
\[
   \sum_{i=0}^{2m-2} y^i B_y y^{2m-2-i}
           =y^{m-1} B_y y^{m-1}=z y^{m-1}.
\]
Only the central term survives. Pairing with a second variation
by the trace gives $zz'$. This is nonsingular on the one-dimensional
kernel of $(D F,D G)$ by Lemma~\ref{lem:identity}.
Lemma~\ref{lem:multipliers} proves the result.
\end{proof}

The coefficient of $zz'$ is one over every field. Taking the cyclic
derivative of $y^{2m}$ would introduce the factor $2m$.

\subsection*{Spherical dimensions for each cyclic order}
\begin{proof}[Proof of Proposition~\ref{prop:input}\textup{(ii)}]
Lemma~\ref{lem:rigid} verifies the two conditions
\eqref{eq:transverse} of Theorem~\ref{th:quiver}. There are two
vertices, each incident with an arrow and of dimension $m$.
The trace weight is $c=2m$, so Proposition~\ref{prop:both} gives
the two objects with $\ell=2m-1$ and Euler images $m\ZZ$.
\end{proof}

\section{Ordinary weight-graded algebras for the two constructions}\label{sec:ordinary}

We now identify the finite-dimensional algebra in the abstract.
In the order-two example the four layers are already given by
an ordinary algebra of dimension $3854$, with the weights retained.
For the family of arbitrary order we can arrange the same
concentration in degree zero by adding one cycle to the potential.
In each case the point is to describe the input to the change of
scalars before taking the quotients.

\subsection*{A criterion in terms of short multiples of the relations}
Recall the notation of Section~\ref{sec:tan}. The arrows have
filtration degree one, the opposite symbols $a^*$ have filtration
degree $N-1$, and the bimodule $L$ of vertex lines has filtration
degree $N$. Write $kQ_{\le j}$ for the space of ordinary paths of
length at most $j$. Put
\begin{equation}\label{eq:ordinary}
 \Lambda_j=kQ_{\le j}/\la b f_a d\mid
                \ell(b)+(N-1)+\ell(d)\le j\ra_k ,
\end{equation}
where $b,d$ are paths and $\ell$ is ordinary length.
This is a quotient of vector spaces. The filtration degree charged
for a relation is $N-1$ even when all its terms are shorter.
Concatenation gives products $\Lambda_j\otimes_S\Lambda_l
\to\Lambda_{j+l}$.

\begin{definition}[Relations among the short multiples]\label{def:shortmult}
Consider the formal symbols
\[
                   a^*,\qquad b a^*,\qquad a^* b
                   \qquad(a,b\in Q_1)
\]
with compatible endpoints. Evaluate $a^*$ as $f_a$. The
\emph{vertex relations} among these symbols are
\begin{equation}\label{eq:vertexrel}
                 e_i\sum_a (a a^*-a^*a)e_i,\qquad i\in Q_0 .
\end{equation}
They evaluate to zero by \eqref{eq:hyper}.
\end{definition}

\begin{proposition}\label{prop:ordinaryalg}
Assume $Q$ has no isolated vertices. Suppose the $f_a$ are linearly
independent, and every dependence among the symbols of
Definition~\ref{def:shortmult} is a linear combination of
\eqref{eq:vertexrel}. Then $F_j A$ is concentrated in cohomological
degree zero for $0\le j\le N$, with $H^0F_j A=\Lambda_j$.
In particular $\M$ is the category of perfect weight-graded
covariant modules on the ordinary category with objects $(i,s)$,
$s=0,1,N-1,N$, and morphisms
\begin{equation}\label{eq:ordinarycategory}
               (i,s)\longrightarrow (l,t)
                   \qquad e_l\Lambda_{t-s}e_i ,
\end{equation}
where negative filtration degrees give zero.
The module $U$ is the given representation on every layer.
\end{proposition}
\begin{proof}
The specified nullhomotopy of $\varphi$ in $A$ gives a map of
filtered $B$-bimodules
\[
                      \cofib(\Theta\to B)\longrightarrow A .
\]
On associated grading it includes the zeroth and first tensor
powers in Lemma~\ref{lem:grfree}. Indeed the factorization through
$tB$ gives the zero map on associated grading, and the universal
nullhomotopy supplies the generator $(\operatorname{gr}\Theta)[1]$.
Higher powers start in filtration degree $2(N-1)>N$. Both filtrations
start in degree zero, so the displayed map is an equivalence through
degree $N$.

By \eqref{eq:theta} and the injectivity in Lemma~\ref{lem:gr},
$F_j\Theta$ is concentrated in cohomological degree zero through
this range. It is zero below $N-1$, the span of the opposite
symbols at $N-1$, and the span of all the symbols modulo
\eqref{eq:vertexrel} at $N$. The hypotheses give injectivity into
$F_j B$ in each case. Taking the cofiber proves the formula.
Its products are induced from $B$ since $F_jB\to H^0F_j A$
is surjective.

Finally the relative morphisms between the generators $P_{i,s}$
are the spaces \eqref{eq:ordinarycategory} in reverse order by
\eqref{eq:layer}. All are concentrated in degree zero. Composition
and its coherences are therefore determined by ordinary composition,
since mapping spaces between weight-graded vector spaces in degree
zero are discrete. Apply Yoneda on the generators and their thick
closure over $\Perf(B\GG_m)$. The assertion for $U$ follows by evaluation.
\end{proof}
\subsection*{Reading the relations from rotations of cycles}
We give a criterion that applies to both examples. Consider a
hyperpotential $f$ in which the terms of greatest length $n-1$
are the cyclic derivatives of a sum of cycles of length $n$,
each with coefficient one. Index the rotations of these cycles
by the cycle and the starting position.

\begin{lemma}\label{lem:separation}
Suppose every arrow occurs in the chosen cycles and any two
distinctly indexed rotations differ in at least three positions.
Then the $f_a$ are linearly independent. Every dependence among
the short multiples of Definition~\ref{def:shortmult} has the form
\begin{equation}\label{eq:diagonalwords}
          \sum_a (u_a\,a f_a + v_a\, f_a a + w_a\, f_a)=0,
\end{equation}
with $u_a+v_b=0$ whenever a rotation starts with $a$ and ends
with $b$.
\end{lemma}
\begin{proof}
The longest words in the $f_a$ come from deleting the first letter
of each rotation. They are all distinct, proving independence.

Compare words of length $n$ in a dependence. For $b\ne a$ a
term of $b f_a$ or $f_a b$ of this length replaces the first or
last letter of a rotation by $b$. The resulting word determines
the rotation, since two candidates would differ in at most two
positions. It then determines the changed position and the
replacement. Thus the coefficient of each such multiple is zero.
This leaves \eqref{eq:diagonalwords}. The coefficient of an
unchanged rotation starting with $a$ and ending with $b$ is
$u_a+v_b$.
\end{proof}

Recall that a rotation starting with $a$ and ending with $b$
has $t(a)=s(b)$. To prove the criterion of
Proposition~\ref{prop:ordinaryalg}, it now suffices to show that
at each vertex $i$ all incoming $u_a$ and outgoing $-v_b$ coincide.
Indeed subtracting that common multiple of \eqref{eq:vertexrel}
at each vertex leaves only the independent $f_a$.

\subsection*{The algebra of dimension \texorpdfstring{$3854$}{3854}}
Return to the representation \eqref{eq:point} of
Section~\ref{sec:short}, with the relations \eqref{eq:sixrel}
and $N=6$.

\begin{proposition}\label{prop:words}
For the representation \eqref{eq:point} one may take $\M$ to be
the perfect weight-graded modules of the ordinary category
\eqref{eq:ordinarycategory}. The sum of its morphism spaces has
dimension $3854$ over every field.
\end{proposition}
\begin{proof}
The terms of length five in \eqref{eq:potential} are
\[
                         hpxqy,\qquad rqpqy .
\]
Distinct rotations of the first word disagree everywhere.
For the second word only the two occurrences of $q$ can give a
match under a nontrivial rotation. Between the two words only
$p,q,y$ can match. Matching both $p$ and $y$ is impossible since
their cyclic distances differ. Thus Lemma~\ref{lem:separation}
applies.

Reading the first and last letters of the rotations gives
\[
 \begin{array}{c|l}
  \text{vertex }1&u_x=-v_p=u_q=-v_x=-v_r,\\
  \text{vertex }2&u_h=-v_y=u_r,\qquad u_p=-v_h=-v_q=u_y .
 \end{array}
\]
At vertex two it remains to equate $u_r$ and $-v_q$. Compare the
coefficient of $rxxq$ in \eqref{eq:diagonalwords}. It is $u_r+v_q$
from the cycle $rx^2q$. No $f_a$ contains this word, since deleting
a letter from either cycle of length five leaves at most one $x$.
This proves the criterion over every field.

For the dimension count, there are three arrows out of each
vertex. Hence there are $D_j=2\sum_{i=0}^j3^i$ paths of length
at most $j$. The four layers give four diagonal blocks and six
forward blocks with gaps $1,1,4,5,5,6$. Before relations this gives
$4D_0+2D_1+D_4+2D_5+D_6=3908$. Each gap five imposes six
relations. At gap six there are six symbols, $3^2+3^2$ left
multiples and $2^2+4^2$ right multiples, counted by common source
and common target respectively. The two vertex relations leave
$44-2=42$ independent equations. The dimension is therefore
$3908-12-42=3854$.
\end{proof}
\subsection*{Choosing the cycle in the six-arrow quiver}
Keep the quiver of Section~\ref{sec:example}. Thus $p,q$ connect
the vertices in both directions, $x,y,h$ are loops, and the two
arrows $h,r$ act by zero.

\begin{proposition}\label{prop:ordall}
In Proposition~\ref{prop:input}(ii) one can start with an ordinary
finite-dimensional weight-graded algebra with eight vertex
idempotents. The same two changes of scalars and the same projection
as in Proposition~\ref{prop:both} give the required spherical objects.
\end{proposition}
\begin{proof}
Choose a closed walk containing every composable pair, by listing
the pairs and joining the successive endpoints by paths.
This is possible because the quiver is strongly connected.
For each of $x,y,h$ insert a run of that letter longer than the
initial walk at one occurrence of the letter. Make the run of $h$
at least three letters long. Each of the three letters now has
a unique longest cyclic run. Lengthen the run of $y$ until the
weight of the walk is at most $-2m$ and its length exceeds the
longest term of \eqref{eq:relations} by at least two. At vertex
two insert copies of the cycle $pq$, of weight one, to bring
the weight to exactly $-2m$. Insert them between the two arrows of an occurrence of $qp$.
The resulting word $q(pq)^a p$ still contains $qp$, and no
longest run is split.

The set of positions occupied by each of $x,y,h$ has trivial
stabilizer under cyclic shifts, since such a shift would preserve
the start of the unique longest run. A rotation that changes at
most two positions must preserve the set of positions of at least
one of these three letters. Indeed the letter counts do not change,
so any two changed positions can only interchange their letters.
This gives the separation required in Lemma~\ref{lem:separation}.

Call the resulting cycle $C$. Each term in $\partial_a C$ and
each of its first variations contains an unchanged occurrence of
$h$, since $C$ contains at least three. All these values vanish at
the representation. Adding $\partial_a C$ therefore preserves
the weight, the solution and its rigidity. Take $N$ one more
than the length of $C$. By Lemma~\ref{lem:separation} we have
$u_a=-v_b$ for every $t(a)=s(b)$, since every composable pair
occurs in $C$. Thus only the vertex relations remain. Apply
Propositions~\ref{prop:ordinaryalg} and~\ref{prop:both}.
\end{proof}
\ifdim\dimexpr\pagegoal-\pagetotal\relax<31\baselineskip\newpage\fi
\subsection*{Provenance}
Tang's construction of large presilting objects \cite{Tang}
motivated the search for a nonprimitive Euler pairing.

OpenAI Codex developed the mathematical arguments and generated
the manuscript and \LaTeX{} source in a research conversation
on geometricity. The manuscript has not been independently reviewed.


\begin{thebibliography}{BGT}
\bibitem[AGH]{AGH} B. Antieau, D. Gepner and J. Heller,
\bibpaper{1610.07207}{$K$-theoretic obstructions to bounded $t$-structures}
\bibitem[BGT]{BGT} A. J. Blumberg, D. Gepner and G. Tabuada,
\bibpaper{1001.2282}{A universal characterization of higher algebraic $K$-theory}
\bibitem[BGT$'$]{BGTm} A. J. Blumberg, D. Gepner and G. Tabuada,
\bibpaper{1103.3923}{Uniqueness of the multiplicative cyclotomic trace}
\bibitem[BL]{BL} R. Burklund and I. Levy,
\bibpaper{2112.14723}{On the $K$-theory of regular coconnective rings}
\bibitem[BPP]{BPP} N. Broomhead, D. Pauksztello and D. Ploog,
\bibpaper{1312.5203}{Discrete derived categories I: homomorphisms, autoequivalences and $t$-structures}
\bibitem[Gi]{Gi} V. Ginzburg,
\bibpaper{math/0612139}{Calabi--Yau algebras}
\bibitem[HA]{HA} J. Lurie,
\href{https://www.math.ias.edu/~lurie/papers/HA.pdf}{\emph{Higher Algebra}}, September 2017.
\bibitem[HSS]{HSS} M. Hoyois, S. Scherotzke and N. Sibilla,
\bibpaper{1511.03589}{Higher traces, noncommutative motives, and the categorified Chern character}
\bibitem[Ke]{Ky} B. Keller,
\bibpaper{0908.3499}{Deformed Calabi--Yau completions}
\bibitem[La]{La} S. Ladkani,
\bibpaper{1403.6814}{$2$-CY-tilted algebras that are not Jacobian}
\bibitem[Or]{Or} D. Orlov,
\href{https://arxiv.org/pdf/1402.7364\#page=26}{Definition 4.3 and Question 4.4 on geometric noncommutative schemes}, \arxiv{1402.7364}.
\bibitem[Tam]{Tam} G. Tamme,
\bibpaper{1703.03331}{Excision in algebraic $K$-theory revisited}
\bibitem[Tan]{Tang} Q. Tang,
\href{https://hexagonmath.org/pdf/2612.00528v1}{\emph{Counterexamples to Happel's summand conjecture}}, Hexagon 2612.00528v1.
\end{thebibliography}
\end{document}